\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gen}{\mathcal G}
\newcommand{\Cyc}{\mathbf C}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Nm}{\mathrm N}
\title[Tame ramification and genus groups]{Relative genus groups with a fixed number of tame ramified primes}
\hypersetup{pdftitle={Relative genus groups with a fixed number of tame ramified primes},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
Over an arbitrary number field we classify the ordinary relative genus groups of elementary abelian extensions of fixed degree with a prescribed number of tame ramified primes and no ramification at infinity. The maximal unramified subextension can be prescribed. Each cyclic \(p\)-primary factor of a subgroup of the base class group can grow by one step. We give the exact budget for these increases and for additional elementary factors. Conditional on the unramified subextension, the limiting group in discriminant order is described by a uniform random linear map over the prime field. We compute the leading constants and extend the distribution to fields containing a prescribed subfield. This gives simultaneous control of genus groups and elliptic rank growth at every sufficiently large fixed ramification count, with the rank supplied by the subfield.
We also compute the number of independent characters ramified
only at new primes. For two fixed elliptic curves over the rationals,
a restriction on these primes gives simultaneous rank growth
outside any prescribed real multiquadratic field unramified at two.
Without a prescribed field, every character in this family contributes
rank one to each curve, and the minimum ramification count for
each possible genus group is attained. Using a varying
auxiliary Heegner field, the lower proportion in each
genus stratum with both ranks equal to the degree is
at least \(9^{-n}\) for fixed degree and fixed number
\(n\) of ramified primes. For three curves we obtain
\(27^{-n}\).
For a growing number of ramified primes up to any fixed multiple of the iterated logarithm of the norm bound, we obtain a uniform relative asymptotic even at a prescribed evaluation kernel. At the logarithmic scale the joint correction for this kernel
and the old inertia rank is a finite average of Euler products.
We also allow the prescribed subfield and exclusions to move. A positive integral gives relative errors for individual kernels with up to \((\log Y^\prime)^{1/3-\epsilon}\) new primes, where \(Y^\prime\) is the remaining product budget. For moderate deletion mass we give a scalar correction.
We also allow the base and the Galois extension defining the prime classes to vary in an explicit discriminant range, retaining any exceptional real zero in the main term.
Local comparison on logarithmic cells allows almost linearly many slots in the logarithm of the budget for a fixed field.
Counting exactly when less than one logarithmic unit remains above the slot minima removes the condition on the total number of slots. The required norm cutoff then depends on the largest block alone and in one block only on the prime cutoff.

The same relative comparison holds with nonnegative weights, including local incidence probabilities for marked primes of binary form values. A convex condition on
the free log norms is allowed if the resulting region contains
a cube of controlled size. The weights may vanish on its boundary.

For supports drawn from distinct represented hyperelliptic twists
we obtain a joint limit for the centered logarithm of the simultaneous
rank and the least normalized height, allowing the genus dimension
to vary. We give a relative count of fields using the full support
uniformly in the subspace dimension. For nested supports
controlling two and three elliptic curves we count towers with
two prescribed genus dimensions. We obtain a Gaussian transition
for their existence and a conditional law for a relative
Mordell--Weil index. Under truncated Vojta on powers of the
line these twist statistics hold without a height cutoff, also
under subcritical power weights in the least height.
\end{abstract}
\maketitle
\enlargethispage{3pt}\tableofcontents

\section{Introduction}
The tame Gras--Munnier criterion relates cyclic extensions with a prescribed ramification set to dependence among Frobenius elements. We use the perspective of Hajir, Maire and Ramakrishna \cite{hmr}. Once the set is allowed to vary, a second question arises. Which elementary divisors of the relative genus group are compatible with a given number of ramified primes, and what are the relative frequencies of the possible answers?

The class field calculation belongs to the theory of genus fields \cite{froh,fur}. Frei, Loughran and Newton \cite{fln} study the distribution of genus numbers for abelian groups. The prime statistics of \cite{miller} address a different regime. Here the base is arbitrary. We first fix the number of ramified places and then allow it to grow on the iterated logarithm scale. In particular we allow a nontrivial unramified subextension. The virtual-unit calculation in \cite[Proposition 5.1]{types} treats powers when inertia generates. We supply the calculation for general inertia rank, count the choices of global characters and determine the resulting distribution. We make no priority claim for the cyclic existence criterion or the genus-number formula.

\subsection{Conventions and parameters}
Fix a number field \(K\), a prime \(p\), and integers \(m\ge r\ge1,\ n\ge r\). Let \(C=\Cl(K)\) be the ordinary class group written additively. Write \(\Cyc_a\) for the cyclic group of order \(a\), \(f=\dim_{\F_p} C[p]\), \(U=\mathcal O_K^\times/\mathcal O_K^{\times p}\) and \(u=\dim_{\F_p}U\). All vector spaces below are over \(\F_p\). Fix a subgroup \(C_0\) with
\[
 pC\subseteq C_0\subseteq C,\qquad [C:C_0]=p^{m-r}.
\]
In particular \(m-r\le f\). Write \(\mathcal H_0\) for the unramified class field attached to \(C_0\), with real places split. Fix a finite set \(\Sigma\) of finite primes containing all primes over \(p\).

We count \(K\)-isomorphism classes in a fixed algebraic closure of Galois extensions \(L/K\) with group \(D=\F_p^m\) up to isomorphism, ramified at exactly \(n\) finite primes, all outside \(\Sigma\), and split at the real places. Require \(L\cap\mathcal H_K=\mathcal H_0\), where \(\mathcal H_K\) is the ordinary Hilbert class field. Thus the inertia images span an \(r\)-dimensional subspace of \(D\). The group \(\Gen(L/K)\) is the Galois group over \(L\) of the largest extension containing \(L\) that is abelian over \(K\), unramified at finite places over \(L\), and split at the real places of \(L\). Put \(q=n-r\) and write
\[
 C_0[p^\infty]\simeq\bigoplus_{j\ge1}\Cyc_{p^j}^{a_j}.
\]
All but finitely many of the \(a_j\) vanish. The unramified case \(n=r=0\) is separate. Then \(L=\mathcal H_0\) with index \(p^m\), and the genus group is \(C_0\).

\subsection{Main results}
\begin{introtheorem}[Exact realization]\label{real9}
The prime-to-\(p\) part is that of \(C\). The possible \(p\)-parts are exactly
\[
 \Cyc_p^{\,q-b-\sum_j e_j}\oplus
 \bigoplus_{j\ge1}\left(
 \Cyc_{p^j}^{\,a_j-e_j}\oplus\Cyc_{p^{j+1}}^{\,e_j}\right),
 \quad 0\le b\le u,\quad 0\le e_j\le a_j,\quad
 b+\sum_j e_j\le q ,
\]
with integral parameters. Each possibility occurs infinitely often. For any prescribed increases \(e_j\) and any \(z\ge0\) additional elementary factors the possible numbers of ramified primes form the full interval
\[
 r+z+\sum_j e_j\ \le n\le\ r+z+\sum_j e_j+u.
\]
In the case \(r=m\) the fields may be chosen disjoint from an arbitrary fixed finite extension of \(K\).
\abcproof{realproof9}
\end{introtheorem}

We now specify a probability law for these groups. Define the space of virtual units and the map \(\rho\) by
\[
 V=\{\alpha\in K^\times:p\mid v(\alpha)\ \text{at all finite places}\}/K^{\times p},
 \qquad \rho([\alpha])=[\mathfrak a]\quad ((\alpha)=\mathfrak a^p).
\]
Valuations are normalized to have image \(\Z\). The sequence
\(0\to U\to V\xrightarrow{\rho} C[p]\to0\) is exact by the definition of a principal ideal. Put \(d=u+f\). Choose a uniform linear map \(Z:V\to\F_p^q\), so its entries in any fixed bases are independent and uniform. Write \(b=\dim Z(U)\) and let
\[
 \bar Z:C[p]\to\F_p^q/Z(U)
\]
be induced by \(Z\). Put \(W_j=C_0[p]\cap p^{j-1}C_0\), \(d_j=\dim\bar Z(W_j)\) and \(e_j=d_j-d_{j+1}\).

For \(X>0\) define
\[
 a=(p-1)p^{m-1},\quad Y=(X/|\operatorname{disc}K|^{p^m})^{1/a},
 \quad h=[K(\mu_p):K].
\]
Let \(g_{n,r}\) count \(r\times n\) matrices of rank \(r\) with every column nonzero. Put
\[
 B_{m,r}=p^{r(m-r)}\prod_{i=0}^{r-1}(p^r-p^i),\qquad
 \kappa=\frac{p^{rf}g_{n,r}}{B_{m,r}\,h^n p^{rd}}.
\]

\begin{introtheorem}[A finite random matrix law]\label{law9}
The number of fields above with absolute discriminant at most \(X\) is
\[
 (\kappa+o(1))\frac{Y(\log\log Y)^{n-1}}{(n-1)!\log Y}.
\]
The limiting relative frequency of each genus group equals the probability that the displayed random map gives that group by Theorem~\ref{real9}. In particular the probabilities are rational and independent of \(\Sigma\). No roots of unity in \(K\) are required.
\abcproof{lawproof9}
\end{introtheorem}

For example if \(K=\Q\), \(p=2\) and \(n=r=m=1\), real splitting and avoidance of two select primes \(1\bmod4\). The formula gives \(\kappa=1/2\). If \(q=0\), every row of local virtual-unit evaluations must vanish, even if \(C_0\ne C\).

\subsection{Containing a prescribed field}
Fix an elementary abelian \(p\)-extension \(F_\star/K\) of degree \(p^{a_\star}\) with inertia spanning, split at real places, ramified at a set \(T_\star\) of \(n_\star\) finite primes outside \(\Sigma\). Here \(0<a_\star<r\), \(n>n_\star\). Fix a basis of its group. Choosing coordinates on the residue units modulo \(p\)-th powers at these primes gives the inertia matrix and the evaluation of virtual units
\[
 P_\star:\F_p^{n_\star}\twoheadrightarrow\F_p^{a_\star},\qquad
 E_\star:V\longrightarrow\F_p^{n_\star}.
\]
An inertia column is the image of the local generator by reciprocity. An evaluation row takes the residue of a representative after removing its valuation by a power of a uniformizer. This is well defined modulo \(p\)-th powers. Put
\[
 d_\star=\rk E_\star,\quad V_\star=\ker E_\star,\quad
 t=r-a_\star,\quad \nu=n-n_\star,\quad
 Y_\star=Y/\prod_{v\in T_\star}\Nm v ,
\]
where \(\Nm\) is the absolute ideal norm. Let \(\lambda\) denote the dimension of the span of the inertia groups at the \(\nu\) additional primes. Write \(\genfrac{[}{]}{0pt}{}{t}{\lambda}_p\) for the number of \(\lambda\)-planes in \(\F_p^t\).

\begin{introtheorem}[Distribution with a prescribed subfield]\label{seed10}
Among the fields of Theorem~\ref{law9} containing \(F_\star\), the possible strata are exactly
\[
 1\le\lambda\le\min(t,\nu),\qquad
 t-\lambda\le n_\star-a_\star-d_\star .
\]
For such a stratum write \(c=t-\lambda\) and put
\[
 M_\lambda=\genfrac{[}{]}{0pt}{}{t}{\lambda}_p\,g_{\nu,\lambda}
 p^{\lambda n_\star+a_\star c}
 \prod_{i=0}^{c-1}(p^{n_\star-a_\star-d_\star}-p^i).
\]
The number through discriminant \(X\) is asymptotic to
\[
 \frac{p^{tf}M_\lambda}
 {p^{t(m-t)}|\GL_t(\F_p)|\,h^\nu p^{\lambda d}}\,
 \frac{Y_\star(\log\log Y_\star)^{\nu-1}}{(\nu-1)!\log Y_\star}.
\]
Within the stratum the limiting evaluation kernel is the kernel of a uniform linear map \(V_\star\to\F_p^{\nu-\lambda}\), as a subspace of \(V\). Every subspace \(B\subseteq V_\star\) of codimension at most \(\nu-\lambda\) in \(V_\star\) occurs with positive frequency, and no other kernel occurs. For this kernel use Theorem~\ref{real9} with
\[
 b=u-\dim(B\cap U),\qquad d_j=\dim W_j-\dim(W_j\cap\rho(B)),\qquad e_j=d_j-d_{j+1}.
\]
\abcproof{seedproof10}
\end{introtheorem}

One can therefore keep rank growth already present in a fixed field and prescribe both the total number of ramified primes and a compatible genus group. The rank assertion is inherited from that field. There is also a separate result for new characters.
Proposition~\ref{oldrank19} computes their dimension when one
requires them to be unramified at all the old primes, modulo
unramified characters. Proposition~\ref{rankgain19} and
Corollary~\ref{noseed19} apply this to two elliptic curves
over \(\Q\). The arithmetic input is a theorem of Kriz and Li
on individual quadratic twists. We count the fields satisfying
the simultaneous prime conditions, retaining the genus group
and the dimensions of both inertia spans. Their joint correction
in Corollary~\ref{joint19} uses the kernel of the new rows
alone, which may differ from the kernel of all rows.

\subsection{A growing number of ramified primes}
In Theorem~\ref{law9} put \(Y'=Y,\ N=n,\ R'=r,\ V'=V\). For a stratum of Theorem~\ref{seed10} put \(Y'=Y_\star,\ N=\nu,\ R'=\lambda,\ V'=V_\star\). Let \(E\) be the matrix of virtual-unit evaluations at all ramified
primes, using the same residue convention as for \(E_\star\).
The kernel means \(\ker E\) in the first case and the kernel of the stacked evaluation \((E_\star,E_1)\) in the second, with \(E_1\) the rows for the new primes. These symbols are local to this extension. In these prime counts \(L\) denotes the scalar \(\log\log Y'\).
Let the colors \(c\) be the orbits in \(V^*\) under nonzero rescaling, including the singleton zero. Let \(\mathcal P_c\) be the primes of that type from Lemma~\ref{rows9}, with the same exclusions as in the count, including the old primes when applicable. Define
\[
 \delta_c=\frac{|c|}{hp^d},\qquad
 M_c=\lim_{z\to\infty}\left(\sum_{v\in\mathcal P_c,\,\Nm v\le z}
              \frac1{\Nm v}-\delta_c\log\log z\right).
\]
For nonnegative \(z_c\), put \(a_0=\sum_c z_c,\ x_c=z_c/\delta_c\), and define, with Euler's constant \(\gamma\),
\[
 \Psi(\mathbf z)=\frac{e^{-\gamma a_0}}{\Gamma(1+a_0)}
 \prod_c\left[e^{M_c x_c}\prod_{v\in\mathcal P_c}
       (1+x_c/\Nm v)e^{-x_c/\Nm v}\right].
\]
For any \(B\subseteq V'\) a subspace, let \(\pi_c(B)\) be the proportion of the annihilator of \(B\) in \(V^*\) lying in \(c\).

\begin{introtheorem}[Uniform counts down to individual kernels]\label{uniform11}
Fix \(K,p,\Sigma\), and the old field when present. Let \(Y'\to\infty\), with all admissible dimensions allowed to vary and
\(1\le N\le A L\) for any fixed \(A>0\). For every possible kernel \(B\subseteq V'\), the count with this kernel is, up to a uniform relative factor \(1+o(1)\), the product of
\begin{enumerate}
\item the main term for the total count in Theorem~\ref{law9} or the stratum count in Theorem~\ref{seed10},
\item the probability that a uniform map \(V'\to\F_p^{N-R'}\) has kernel \(B\),
\item the positive factor \(\Psi((N/L)\boldsymbol\pi(B))\).
\end{enumerate}
For an impossible kernel the count is zero. Sum the resulting terms to count any union of possible kernels, including individual genus groups. In particular all original formulas hold with relative error \(o(1)\) if \(N=o(L)\).
\abcproof{uniformproof11}
\end{introtheorem}
The dependence on \(B\) matters when \(N\) is comparable with \(L\). Frequencies then require division by the correspondingly corrected total. The prime-product estimate is related to the Sathe--Selberg range and to Meng's work on prescribed arithmetic progressions \cite{meng11}. Here the virtual-unit kernel can be prescribed even for events of small probability and varying inertia rank.

\subsection{Moving the prescribed field}
We use a positive integral in place of the fixed Euler correction when many local conditions vary. The colors are the same finite partition by virtual-unit rows as above, before imposing moving exclusions. Here is the convention for this integral, also applicable to any fixed disjoint family of Chebotarev sets of positive densities \(\delta_c\).

Write \(T=\log Y'\), choose \(0<\alpha<1\), and put \(W=\exp(T^\alpha)\). Given \(N\) labeled slots of specified colors, a deletion set \(\mathcal D\) of primes, and an optional ordered partition into \(t\) nonempty blocks, define \(\mathcal I\) as follows. In each slot of color \(c\) use either
\begin{itemize}
\item a prime ideal of that color outside \(\mathcal D\), of norm \(x\le W\), with counting measure, or
\item the variable \(W<x\le Y'\) with measure \(\delta_c\,dx/\log x\).
\end{itemize}
Sum over these choices and integrate the product measure with \(\prod x\le Y'\), keeping the prime ideals in discrete slots distinct and the block products strictly increasing. For one block the order requirement is void. Equal norms of different ideals in discrete slots remain distinct choices. The integral only needs a prime list through \(W\).

Return to Theorem~\ref{uniform11}. For a possible kernel \(B\), take the conditional experiment on new evaluation rows in its proof. For each row matrix let \(\mathcal I_B\) be the preceding integral with one block and the colors of its rows. Delete all exclusions and old primes. Write \(C_B\) for the product of items one and two in Theorem~\ref{uniform11}, allowing the dimensions and field data to vary.

\begin{introtheorem}[A moving subfield and many new primes]\label{moving12}
Fix \(K,p\) and \(0<\alpha<1\). The prescribed field, its degree, its number of ramified primes, the exclusions, and all admissible dimensions may vary. Assume \(T\to\infty\) and
\[
 |\mathcal D|\le \exp(T^\alpha/2),\quad
 N\log(2T)=o(T^{\alpha/2}),\quad N T^\alpha=o(T).
\]
For every possible kernel the count is
\[
 C_B\,\mathbb E\left[
 \frac{\mathcal I_B}{N(Y'/T)(\log T)^{N-1}\prod_c\delta_c^{n_c}}
 \right]\left(1+O(e^{-c_0 T^{\alpha/2}})\right),\qquad c_0>0 ,
\]
where \(n_c\) counts rows of color \(c\). The experiment and the denominator both use the current parameters. Impossible strata and kernels give zero. In particular one may take \(N\le T^{1/3-\epsilon}\) for fixed \(0<\epsilon<1/3\), with \(\alpha=2/3\).
\abcproof{movingproof12}
\end{introtheorem}
This is an integral main term with a subpower prime cutoff, with no claim of a fixed limiting probability. A second formula below retains a scalar correction in a smaller range.

\subsection{Chebotarev data of growing degree}
We now allow \(K,p\) to vary. In this subsection and its proof,
write \(E_{\rm ev}\) for the evaluation matrix and reserve \(E\)
for a finite Galois extension of \(K\) containing
\(K(\mu_p,\sqrt[p]{V})\), the field obtained by adjoining the
\(p\)-th roots of unity and of representatives of the virtual units. Put
\(D_E=|\operatorname{disc}E|\), \(d_E=[E:\Q]\), and
\[
 B_E=\log(3D_E d_E^{d_E}),\qquad
 H_E=\min(T^\alpha/B_E,\sqrt{T^\alpha/d_E}).
\]
Identify each row color with the inverse image of its orbit under
restriction to \(K(\mu_p,\sqrt[p]{V})\), a union of conjugacy
classes in \(\Gal(E/K)\). Exclude primes ramified in \(E\) in the new slots,
counting extra deletions in \(\mathcal D\).

Retain the possible exceptional term of \cite[Theorem 1.1]{tz12}.
If \(E\ne\Q\), take the possible real exceptional zero \(\beta_E\)
and signs \(\theta_C\) there. In its absence, also for \(E=\Q\),
omit the second term in every parenthesis. Replace the continuous
density in \(\mathcal I\) of color \(c\) above \(W\) by
\[
  \sum_{C\subseteq c}\frac{|C|}{|\Gal(E/K)|}
             (1-\theta_C x^{\beta_E-1})\,\frac{dx}{\log x},
\]
summing over conjugacy classes. Call the result
\(\mathcal I^{\rm exc}\). Put \(\kappa_E=1\) in the absence of a zero
and \(\kappa_E=1-W^{\beta_E-1}\) otherwise.

\begin{introtheorem}[Growing color fields]\label{vary13}
Assume \(T\to\infty\) and replace the three size conditions in
Theorem~\ref{moving12} by
\[
 |\mathcal D|\le e^{T^\alpha/2},\qquad
 \limsup N T^{\alpha-1}<1,\qquad
 N\log(2Td_E/\kappa_E)=o(H_E).
\]
Then its counting formula holds with \(\mathcal I^{\rm exc}\)
and relative error \(O(\exp(-c_1H_E))\) for an absolute \(c_1>0\).
One may instead impose \(N(\log(2T)+B_E)=o(H_E)\) in the last
condition, without any zero test. In particular, subject to the
deletion bound it suffices that
\(B_E\ll T^\xi,\ 0<\xi<\alpha/3\), and
\[
 N\le T^\omega,\qquad
 0\le\omega<\min(1-\alpha,(\alpha-3\xi)/2).
\]
The integral still uses the exceptional term when present.
\abcproof{varyproof13}
\end{introtheorem}
For instance \(\alpha=3/4,\ \xi=1/12\) permits any fixed
\(\omega<1/4\). There is no uniformity over fields of unrestricted
discriminant.

\subsection{A relative estimate on short logarithmic cells}
Continue with the colors and possible exceptional zero of
Theorem~\ref{vary13}. We allow a general cutoff \(W=\exp(U_0)\)
with \(U_0\to\infty\) and put
\[
 H_*=\min\{U_0/B_E,\sqrt{U_0/d_E}\}.
\]
All error constants below are uniform in the colors. With one
block use precisely the previous integral \(\mathcal I^{\rm exc}\)
at this cutoff. In the ordered count \(t\ge1\) denotes the number
of blocks and their positive sizes satisfy \(\sum_{i=1}^t m_i=N\).
For ordered blocks of sizes \(m_1,\ldots,m_t\)
put \(m_*=\max_i m_i\). For \(t>1\) make the following modification.
For each \(j=0,\ldots,t\) sum exactly over the first \(j\) blocks
with each block product at most \(W^{m_*}\). In the remaining
blocks require each block product to exceed \(W^{m_*}\), using
the original discrete and continuous slot rule at \(W\).
Sum over \(j\), imposing the original strict order and total product
bound. All discrete ideals throughout are distinct. Call this quantity
\(\mathcal I_*\), with the one-block convention above. It requires
an ideal list through at most \(W^{m_*}\), or just \(W\) for one block.

\begin{introtheorem}[Many slots without an exponential loss in their number]\label{cells14}
For any fixed \(0<\epsilon<1\), suppose
\[
 |\mathcal D|\le e^{U_0/2},\qquad
 t m_* U_0\le(1-\epsilon)T,\qquad \log(2T)=o(H_*).
\]
The labeled count of Lemma~\ref{subst13} is
\[
 \mathcal I_*\big(1+O_\epsilon(\exp(-c_*H_*))\big)
\]
with an absolute \(c_*>0\), also for arbitrary disjoint
nonempty unions of conjugacy classes. In one block, the
kernel formula of Theorem~\ref{moving12} holds with
\(\mathcal I_*\) in the variable-field setting of
Theorem~\ref{vary13} under these conditions.
\abcproof{cellproof14}
\end{introtheorem}
One can take \(U_0=B_E(\log(2T))^2 f(T)\) for any
\(f(T)\to\infty\) consistent with the other inequalities. Indeed
\(B_E\gg d_E\). With fixed field and one block this permits
\(N\le T^{1-\epsilon}\) for any fixed \(0<\epsilon<1\)
and sufficiently few deletions. No hypothesis excluding an
exceptional zero enters. The benefit of the modified integral
for several blocks is a uniform relative estimate even when
a short interval is squeezed between two discrete products.

\subsection{An estimate for arbitrary slot arrays}
Use the preceding freezing rule. In several blocks let \(P_0\)
be the log product in the frozen prefix and let \(k\) count
the blocks following it. If \(k>0\) put
\(R_0=T-P_0-km_*U_0\).
For one block freeze just the slots at or below \(U_0\).
Let \(P_0\) be their log sum and let \(u\) count the other
slots. For \(u>0\) put \(R_0=T-P_0-uU_0\).
In both conventions count fully frozen tuples directly and
discard choices violating the frozen tests. Each block after
the prefix must have a free slot in the multiblock convention.
Define \(\mathcal I_\dagger\) by using zero for \(R_0\le0\),
exact completions with all tests for \(0<R_0<1\), and the
integral of \(\mathcal I_*\) for \(R_0\ge1\).
Apply these three rules only when free slots remain.

\begin{introtheorem}[Exact completion near the budget boundary]\label{budget15}
With \(T\to\infty,\ U_0\to\infty\) assume only
\[
 |\mathcal D|\le e^{U_0/2},\qquad \log(2T)=o(H_*).
\]
For arbitrary positive block sizes the conclusions of
Theorem~\ref{cells14} hold with \(\mathcal I_\dagger\)
in place of \(\mathcal I_*\) and relative error
\(O(\exp(-cH_*))\) for an absolute \(c>0\).
It suffices to list primes through
\(\exp(m_*U_0+1)\) in several blocks and \(\exp(U_0+1)\)
in one block. A zero main term gives an exact zero.
\abcproof{budgetproof15}
\end{introtheorem}
For a fixed field in one block one can take
\(U_0=(\log(2T))^3\) with polynomially many exclusions.
This uses a list of norms at most \(\exp(o(T))\) independently
of \(N\). The number of discrete assignments can still be large.

\subsection{Local weights and simultaneous tests}
For each complete choice of discrete data in Theorem~\ref{budget15}, attach a nonnegative coefficient. This choice includes the slot colors, frozen identities and positions. In a term with free log norms \(y=(y_1,\dots,y_u)\), allow a further positive factor \(w(y)\) defined on the full free box \([U_0,T+1]^u\) with
\[
 |\log w(y)-\log w(y')|\le L\sum_i |y_i-y_i'|,
 \qquad \log(2+L)=o(H_*).
\]
Use the same rule on the primes and in the integral. Discard terms of identically zero weight. Fully discrete and exact completion terms may carry arbitrary nonnegative weights, evaluated exactly. Use finite sums, or convergent sums of these rules.

\begin{introtheorem}[Weighted relative comparison]\label{weights16}
Under the hypotheses of Theorem~\ref{budget15}, the weighted labeled prime sum equals the weighted \(\mathcal I_\dagger\) up to relative error \(O(\exp(-cH_*))\), for an absolute \(c>0\). The zero assertion persists. For positive total mass the normalized distributions on discrete choices differ in total variation by \(O(\exp(-cH_*))\), also after conditioning on any event of positive mass in those choices.
\abcproof{weightproof16}
\end{introtheorem}
One may multiply each free density by a local probability depending on its color and norm. The theorem allows a joint weight that does not factor. The next theorem gives a boundary argument for sharp tests.

\subsection{Sharp cuts in the free logarithmic coordinates}
In each integral term of Theorem~\ref{weights16}, let \(u\) count
the free coordinates. They are logarithms of norms. Intersect
their domain with any further Borel convex set, keeping all
original tests. Write \(D_*\) for this intersection. It may depend
on every frozen choice, including all the colors. We allow empty
intersections. Otherwise suppose that \(D_*\) contains a closed
cube of radius \(\sigma_*>0\) in the maximum norm. Allow an additional
bounded nonnegative Borel weight \(g\) on \(D_*\) such that
\[
 g((1-\tau)y+\tau z)\ \ge\ (1-\tau)^h g(y)
 \quad(y,z\in D_*,\ 0<\tau<1),
\]
where \(h\ge0\). In particular \(g\) can be a product of nonnegative
concave functions raised to positive powers of total sum \(h\).
No lower bound on the maximum value is needed.

\begin{introtheorem}[Convex restrictions and vanishing weights]\label{convex18}
Under the hypotheses of Theorem~\ref{weights16}, assume uniformly
over the nonempty terms that
\[
             \log(2+h+\sigma_*^{-1})=o(H_*).
\]
The conclusions of that theorem hold with these extra restrictions
and weights on both sides, including the statement on conditioning.
Exact completions retain all extra tests. Any further terms can be
counted exactly on both sides if their domains lack such a cube.
This last option has no bound on the additional prime list.
\abcproof{convexproof18}
\end{introtheorem}

For example, in one block with \(u\) free slots one may require each
logarithm to lie in a prescribed interval and impose a further lower
bound on their sum. A point at distance at least \(u\sigma_*\) in
the sum constraints and \(\sigma_*\) in the individual constraints,
with strict slack at excluded endpoints, certifies the cube. The
weight may include powers of distances to the faces, vanishing on
included endpoints. Neither the number of inequalities nor the
probability of satisfying them occurs in the error term.

The sampling of represented twists is developed at the end
of the paper. In Section~\ref{nestedsec21} the smaller field
is determined intrinsically by the larger one and the primes
allowed at the lower level. Corollary~\ref{threshold21} identifies
the number of additional primes as the random budget for the
increase in genus dimension. For a fixed sextic the logarithmic
ranks at the two levels have limiting correlation \(1/\sqrt3\).
The stronger geometric hypothesis of Corollary~\ref{free21} is
needed here only for sampling without a cutoff.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Freeze the discrete data};
\node[block] (v) at (0,0) {Control variation on cells};
\node[main] (w) at (4.65,0) {Normalize after conditioning};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Freezing rule\\Theorem~\ref{cells14}};
\node[block] (v) at (0,0) {Residual budget\\Section~\ref{budgetproof15}};
\node[main] (w) at (4.65,0) {All slot arrays\\Theorem~\ref{budget15}};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Relative error\\\cite[Theorem 1.1]{tz12}};
\node[block] (b) at (0,0) {Interior point\\and contraction};
\node[main] (c) at (4.65,0) {Ordered products\\Theorem~\ref{cells14}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Thorner--Zaman\\\cite{tz12}};
\node[block] (b) at (0,0) {Ordered slots\\Lemma~\ref{subst13}};
\node[main] (c) at (4.65,0) {Moving fields\\Theorem~\ref{vary13}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Ordered slots\\Lemma~\ref{hybrid12}};
\node[block] (b) at (0,0) {Conditional rows\\Theorem~\ref{uniform11}};
\node[main] (c) at (4.65,0) {Moving subfield\\Theorem~\ref{moving12}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}
Here the middle step uses only the exact row experiment. Corollary~\ref{smallmass12} instead revisits Lemma~\ref{color11} with deleted primes.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.6,0) {Class field theory\\\cite{neuk,hmr}};
\node[ext] (b) at (0,0) {Kummer theory\\and Chebotarev \cite{neuk}};
\node[ext] (c) at (4.6,0) {Prime ideal theorem\\and partial summation};
\node[block] (d) at (-4.6,-2) {Inertia and powers\\Lemmas~\ref{count9}, \ref{power9}};
\node[block] (e) at (0,-2) {Possible rows\\Lemma~\ref{rows9}};
\node[block] (f) at (4.6,-2) {Products of primes\\Lemma~\ref{landau9}};
\node[main] (g) at (-2.3,-4) {Realization\\Theorem~\ref{real9}};
\node[main] (i) at (2.3,-4) {Frequencies\\Theorem~\ref{law9}};
\foreach \x/\y in {a/d,b/e,c/f,d/g,e/g,e/i,f/i,g/i}
 \draw[arr] (\x)--(\y);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{seed10} uses the same three inputs with a fixed block in the inertia matrix. Corollary~\ref{fixcurve10} combines it with Proposition~\ref{cut9}. The proof keeps the inertia subspace separate from the unramified quotient. The number of homomorphisms with fixed restriction accounts for the factor \(p^{rf}\), and forgetting their coordinates accounts for \(B_{m,r}\).

For Theorem~\ref{uniform11}, Lemma~\ref{color11} replaces the fixed-length prime estimate. Conditional concentration of row types is applied after fixing the kernel, so rare events retain relative precision.
\section{The finite calculation}
Fix an ordered list \(v_1,\ldots,v_n\) of distinct primes outside \(\Sigma\). Write \(\Nm v\) for the residue cardinality. An inertia image of order \(p\) requires \(\Nm v_i\equiv1\bmod p\) by tame local reciprocity. Assume this condition. Identify each residue unit group modulo \(p\)-th powers with \(\F_p\). With \(A=\F_p^n\), let \(E:V\to A\) evaluate at the listed primes, first dividing a representative by a uniformizer to the power of its valuation. The rows are well defined because these valuations are multiples of \(p\). Changing the identifications rescales individual rows.

\begin{lemma}[Counting with prescribed inertia]\label{count9}
The number of fields with exactly this ramification set and prescribed \(\mathcal H_0\) is
\[
 \frac{p^{rf}}{B_{m,r}}
 \#\{P:A\longrightarrow \F_p^r:\rk P=r,\ 
 P\text{ has no zero column},\ PE=0\}.
\]
\end{lemma}
\begin{proof}
Quotient the ideles by \(K^\times\), all archimedean factors, all local units away from the listed primes, and the local units with \(p\)-th power residue at those primes. Denote this finite abelian group by \(J\). Taking finite valuations gives
\[
 0\longrightarrow A/E(U)\longrightarrow J\longrightarrow C\longrightarrow0.
\]
Indeed a principal idele of valuation zero everywhere finite is a global unit. The connecting map from \(C[p]\) to \(A/E(U)\) sends \(\rho(\alpha)\) to \(-E(\alpha)\bmod E(U)\). To see this, lift an ideal whose \(p\)-th power is \((\alpha)\) by local powers of uniformizers. Raising the lift to \(p\) and dividing by \(\alpha\) gives exactly the inverse of the normalized unit at each place. Hence the kernel of \(A\to J/pJ\) is \(E(V)\). This includes the possible relations coming from nonprincipal ideals.

Write the target as \(\F_p^r\oplus C/C_0\), and fix projection onto its second summand to be the canonical map from \(J\). By global reciprocity every field under consideration is obtained in this way, since inertia spans the kernel of the unramified quotient and principal units have order prime to \(p\) in every finite quotient here at the listed places. The first coordinate on inertia must be \(P\) as in the statement. Conversely \(PE=0\) is exactly the condition that it extend to a linear map on \(J/pJ\). It has \(p^{rf}\) extensions because the quotient by the image of \(A\) is \(C/pC\). Surjectivity follows first on the second coordinate and then on its kernel by the rank of \(P\). Nonzero columns ensure exact ramification.

Two epimorphisms with identical kernel differ by precisely one automorphism preserving the second projection. These automorphisms are \((x,y)\mapsto (Sx+Ty,y)\) with \(S\in\GL_r(\F_p)\) and arbitrary \(T:C/C_0\to\F_p^r\). Their number is \(B_{m,r}\). This proves the formula, which is independent of the ordering and of all local scalings.
\end{proof}

\begin{lemma}[The extension giving the genus group]\label{power9}
With \(P\) as above, replace the codomain of \(E\) by \(\ker P\), of dimension \(q\), and compute \(b,d_j,e_j\) as for \(Z\). Then
\[
 |\Gen(L/K)|=|C_0|p^{q-b},\qquad
 |p^j\Gen(L/K)|=|p^jC_0|p^{d_j}\quad(j\ge1).
\]
\end{lemma}
\begin{proof}
Every local inertia factor in \(J\) maps injectively to the target because its order divides \(p\) and its column is nonzero. Thus the class field of \(J\) is unramified over \(L\). Conversely an abelian overfield unramified over \(L\) and split at its real places has inertia mapping injectively into that of \(L/K\). Its reciprocity map therefore kills all the local kernels used to define \(J\). This identifies the desired group with the kernel of the epimorphism out of \(J\).

Projection of that kernel onto the class group gives exactly \(C_0\). A lift of an element of \(C_0\) can be corrected in its first coordinate by an element of \(A\) because \(P\) is onto. Hence
\[
 0\longrightarrow\ker P/E(U)\longrightarrow\Gen(L/K)
 \longrightarrow C_0\longrightarrow0.
\]
The connecting map on \(C_0[p]\) is the restriction of the previous connecting map with values in the smaller kernel. Corrections by inertia are killed by \(p\). Its image on \(W_j\) is precisely the intersection of \(p^j\Gen(L/K)\) with the kernel on the left. Indeed if \(p^jx\) lies in the kernel, \(p^{j-1}x\) lifts a member of \(W_j\). Conversely lift a preimage under \(p^{j-1}\) of any member of \(W_j\), multiply by \(p^{j-1}\) and take the connecting map. This proves both orders. Note that the filtration is inside \(C_0\), not the ambient \(C\).
\end{proof}

\section{Realization over arbitrary bases}\label{realproof9}
\begin{lemma}[Prime symbols]\label{rows9}
At primes with \(\Nm v\equiv1\bmod p\), choose the row of \(E\) up to nonzero scalar. For any subset of \(V^*\) stable under nonzero scalings and of size \(s_0\), the corresponding primes have counting function
\[
 \left(\frac{s_0}{h p^d}+o(1)\right)\frac{x}{\log x}
 \quad(\Nm v\le x).
\]
In particular every individual row can be prescribed up to the choice of local identification.
\end{lemma}
\begin{proof}
Put \(K'=K(\mu_p)\). The extension has degree \(h\mid p-1\), and \(K^\times/K^{\times p}\) injects after scalar extension by applying the norm. The extension of \(K'\) obtained by adjoining \(p\)-th roots of representatives of \(V\) has Galois group over \(K'\) identified with \(V^*\) after a choice of primitive root of unity, by Kummer theory. It is normal over \(K\), with conjugation on this subgroup through the cyclotomic character. The primes in question split completely in \(K'\), away from the fixed exceptions. The Frobenius action on a radical is given by raising its normalized unit residue to the power \((\Nm v-1)/p\). Thus it is the required row after choosing coordinates. This computation also shows that such primes away from \(p\) are unramified in the radical extension, since the valuation has been removed and the unit equation is separable modulo the prime. The prime-counting version of Chebotarev \cite{neuk} applied to the conjugation-stable subset proves the formula. A different basis of the residue quotient provides every nonzero rescaling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{real9}]
For the filtration \(W_j\) the quotient \(W_j/W_{j+1}\) has dimension \(a_j\), by taking the top multiples of generators of the cyclic factors of \(C_0[p^\infty]\). Thus \(0\le e_j\le a_j\) and \(\sum e_j=d_1\le q-b\). Lengthening an order-\(p^i\) cyclic factor by one adds one power of \(p\) to the order of the \(p^j\)-multiple for \(1\le j\le i\), and none afterwards. The proposed direct sum therefore has the orders in Lemma~\ref{power9}. For clarity, if \(J\) is any finite abelian group, let \(c_j(J)\) be the exponent of \(p\) in \(|p^j J|\) for \(j\ge0\). A cyclic summand of length \(i\) contributes \(\max(i-j,0)\). The multiplicity of length exactly \(j\ge1\) is therefore
\[
 c_{j-1}(J)-2c_j(J)+c_{j+1}(J).
\]
The orders just computed thus recover every primary multiplicity at \(p\). The elementary kernel leaves the other primes unchanged.
\end{proof}

\section{Discriminant order}\label{lawproof9}
We include the prime-product estimate to specify the factorial and the normalization of the random matrix.
\begin{lemma}[An ordered product of prime ideals]\label{landau9}
Take \(n\) fixed prime sets with counting functions
\((\delta_i+o(1))x/\log x\), with \(\delta_i>0\). The number of ordered tuples of distinct primes, the \(i\)-th in the \(i\)-th set, with product of norms at most \(Y\), is asymptotic to
\[
 n\left(\prod_i\delta_i\right)\frac{Y}{\log Y}(\log\log Y)^{n-1}.
\]
\end{lemma}
\begin{proof}
For \(n=1\) this is the assumption. Put \(B=Y^{1/\log\log Y}\) for \(n\ge2\) and \(l=\log\log Y\). Partial summation gives reciprocal mass \((\delta_i+o(1))l\) through \(B\). The reciprocal mass from \(B\) through \(Y\) is \(O(1+\log l)\), using the prime counting upper bound in the integral. Tuples of product at most \(Y^{1/2}\) are \(O(Y^{1/2})\) by the ideal count and at most \(n!\) orderings. Otherwise a largest prime norm is at least \(Y^{1/(2n)}\). Choose its index, bound its choices by \(O(Y/(D\log Y))\) for remaining product \(D\), and sum. If another prime exceeds \(B\), this costs \(O(Yl^{n-2}(1+\log l)/\log Y)\), negligible in the claimed estimate.

When the remaining \(n-1\) primes are at most \(B\), their product is at most \(Y^{(n-1)/l}\). The largest prime count through \(Y/D\) is uniformly \((\delta_i+o(1))Y/(D\log Y)\). Excluding norms at most \(B\) is negligible uniformly since \(B=Y^{o(1)}\). The error from collisions among the small primes is negligible in their reciprocal sums by convergence of \(\sum_v(\Nm v)^{-2}\), with no such collisions for just one small prime. Summing over the \(n\) possible unique largest indices proves the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{law9}]
The local tame discriminant exponent is \(a\), because inertia has order \(p\) and the residue degrees times the number of places equal \(p^{m-1}\). Thus the bound becomes the product cutoff \(Y\). For each ordered sequence of row types (zero or a projective line), use Lemmas~\ref{landau9} and~\ref{rows9}. The weight of a type is the number of its vectors divided by \(hp^d\). The count in Lemma~\ref{count9}, also restricted to any one genus type, is invariant under separate nonzero rescalings of rows by rescaling the columns inversely. The genus dimensions do not change. Hence after summing the finite set of types we can sum over all actual matrices \(E\) with common weight \((hp^d)^{-n}\).

Fix \(P\) first. Exactly \(p^{qd}\) maps \(E\) take values in \(\ker P\). After any identification with \(\F_p^q\) these maps have precisely the uniform distribution of \(Z\). Multiplying by \(g_{n,r}\), the factor \(p^{rf}/B_{m,r}\) and the row weight, and dividing by \(n!\) to forget ordering, gives
\[
 \frac{n}{n!}\frac{g_{n,r}p^{rf}p^{qd}}{B_{m,r}(hp^d)^n}
 =\frac{\kappa}{(n-1)!}.
\]
Lemma~\ref{power9} identifies the conditional group distribution. A group with zero probability is impossible by the exact calculation, so does not require a relative error estimate at zero.
\end{proof}

\section{Rank growth on a fixed elliptic curve}\label{curveproof9}
We give a complementary result with a different order of quantifiers. The number of ramified primes now varies. We prescribe the kernel of the virtual-unit evaluation, and hence all genus powers as functions of that number. A fixed auxiliary field costs one quadratic generator.

Let \(p=2\). For an elliptic curve \(A_0/K\) and a point \(P_0\in A_0(K)\), let \(\Omega\) be the set of four geometric points \(Q_0\) with \(2Q_0=P_0\). Define
\[
 B(P_0)=\bigcap_{Q_0\in\Omega}
 \ker\big(V\longrightarrow K(Q_0)^\times/K(Q_0)^{\times2}\big).
\]
This space depends only on \(P_0\bmod 2A_0(K)\), since translating all halves by a rational point preserves their fields. At any finite place of odd residue characteristic a ramified quadratic inertia line evaluates a virtual unit by its quadratic residue symbol after removing its even valuation. We call the joint kernel over ramified places the evaluation kernel. In the following construction the dyadic and real places split.

\begin{proposition}[Cutting down a descent kernel]\label{cut9}
Let \(l\ge1\) and \(B\subseteq B(P_0)\) be any subspace. Put \(\epsilon=0\) if \(B=B(P_0)\) and \(\epsilon=1\) otherwise. There is a family of extensions \(L/K\) of group \(\F_2^{l+\epsilon}\) with inertia spanning the group, with evaluation kernel exactly \(B\), and
\[
 \rk A_0(L)-\rk A_0(K)\ge l\,\rk_{\Z}\operatorname{End}_K(A_0).
\]
Their count through absolute discriminant \(X\) is asymptotic to
\[
 c X^{1/2^{l+\epsilon}}(\log X)^{l-1}\quad(c>0).
\]
The group in Theorem~\ref{real9} has \(m=r=l+\epsilon\), \(n\) the actual ramified count, \(b=u-\dim(B\cap U)\), and
\(d_j=\dim W_j-\dim(W_j\cap\rho(B))\).
\end{proposition}
\begin{proof}
The involution \(Q_0\mapsto P_0-Q_0\) has fixed set \(\Omega\). The quotient has genus zero by Riemann--Hurwitz and a rational point from the origin, so is a projective line. Put infinity off the branch set by a rational change of coordinate. The cover is given by a square root of a separable quartic over \(K\), including its constant multiplier. Indeed the branch divisor gives precisely the odd valuations of the rational function defining the cover and a degree-zero divisor on the line is principal. The root fields are the fields of the individual halves, since the ramification points map bijectively and equivariantly to the branch set. A nonbranch rational point upstairs exists locally at each place, since a smooth elliptic curve with an identity has infinitely many local points. Thus trivial local classes are admissible.

First consider the need for a fixed quadratic field \(J_0\) when \(\epsilon=1\). We require splitting at the dyadic and real places. To enforce this define
\[
 V'=\{[\alpha]\in K^\times/K^{\times2}:v(\alpha)
            \equiv0\bmod2\text{ for }v\nmid2\text{ finite}\}.
\]
It contains \(V\) with finite quotient by the dyadic valuation map. Choose a basis of the annihilator of \(B\) in \(V^*\), extend the functionals arbitrarily to \(V'\), and prescribe each extended functional at two different odd primes, all distinct, outside \(\Sigma\) and of good reduction. This is possible by the Kummer proof of Lemma~\ref{rows9} applied to \(V'\). The sum of these rows is zero on \(V'\). To see sufficiency for splitting, form the idele quotient in Lemma~\ref{count9} with the full dyadic multiplicative groups killed. Finite valuations away from two now give the ideal class group modulo the classes of dyadic primes. Its unit kernel is the image of local residue factors modulo global units away from two. The same lift by powers of uniformizers shows that the relations modulo two are the evaluations of \(V'\): the square of an ideal need only be principal away from two. Hence the sum character on inertia extends globally. The resulting quadratic field \(J_0\) has exactly the selected ramified set, splits at two and infinity, and its kernel on \(V\) is \(B\). If \(\epsilon=0\), take \(J_0=K\).

We give the required special case of the quartic construction of
\cite[Theorems A and B]{types}, forcing a finite set of rows rather
than appealing to a limiting detection result. Write \(G\) for
the integral binary quartic, after clearing denominators by a
square. At a good odd prime dividing a primitive value, Frobenius
fixes a root. Its row therefore vanishes on \(B(P_0)\). Conversely,
if a virtual unit is nonsquare in the field of some root, a
Galois element fixing that root acts nontrivially on a square
root of the unit. Chebotarev in the compositum of the splitting
field and the quadratic fields of \(V\) supplies arbitrarily many
good primes with that action. Conjugation can change the root
but does not change the quadratic character. Select one fresh
prime for each of the finitely many classes outside \(B(P_0)\),
avoiding the fixed exceptions. At each selected prime force
order exactly one for the first block by lifting a simple root,
and order zero on all other blocks. Take norms larger than five
so that a nonroot direction exists. At all other fixed exceptions
including \(\Sigma\), primes over two, primes of bad reduction
and primes ramifying in \(J_0\), use primitive pairs with square
values. Enlarge this set before selecting the rows to exclude
all small primes and all ramification of the auxiliary Galois
extension. These choices are open congruences of fixed modulus.
The real signs are positive.

For the count, put \(d=[K:\Q]\). Choose a small patch with
piecewise smooth boundary and compact closure on
\(|N_{K/\Q}G|=1\) in the archimedean parameter space, in the
allowed signs. This level is regular by homogeneity. Its cone
under positive dilations meets each orbit of the finite group of
\(K\)-linear symmetries of \(G\) at most once per radial level,
by choosing the patch about a generic point. Finiteness follows
from the permutations of the four roots and the finite scalar
kernel. By discreteness of integral elements we can further require
that the ratio of two normalized values, if a unit, be one.
Write \(z_i\) for the absolute value norm in block \(i\) divided
by its fixed exceptional factors, including the prescribed rows.
Require the remaining ideals to be squarefree, pairwise coprime,
and \(1<z_1<\cdots<z_l\). Each block has a private varying prime
and its corresponding inertia line. These lines recover the
quadratic generators by taking the annihilators of all the other
lines and sorting by \(z_i\). Equal fields therefore give equal
value ideals in each block. The radial parameters coincide and
the unit test forces equal values.

Here are details of the sieve and the multiplicity error. In
boxes \(Z_i<z_i\le t Z_i\), for fixed \(t>1\), put \(Y_i=Z_i^{1/4}\).
The archimedean radii are comparable to \(Y_i^{1/d}\). A finite
sieve is counted by lattice volume and the Chinese remainder
theorem. At a remaining prime of norm \(q\) the rejected fraction
is \(O_l(q^{-2})\) by simple lifting, counting nonprimitive pairs
and excluding common divisors. It is smaller than one by the
nonroot test. For the tail, pairs with both entries in the prime
cost \(O(Y_i^2/q^2)\) by separation and \(q\ll Y_i\).
For primitive pairs each root lattice of index \(q^j\),
\(j=1,2\), costs \(O(Y_i^2/q^j+1)\). Two independent points over
\(K\) give a covering radius \(O(Y_i^{1/d})\) after multiplication
by an integral basis, and disjoint fundamental cells give the
volume bound. Otherwise primitive representatives on a single
line differ by units and the compact normalized patch bounds their
number. For squares \(q\ll Y_i^2\), so the constant terms cost
\(o(Y_i^2)\) by the prime ideal theorem. For common primes in
two blocks with \(Y_i\le Y_j\) multiply the depth-one estimates
up to \(q\le Y_i\). Above this bound each first
value has only boundedly many prime divisors, each costing
\(O(Y_j^2/Y_i)\) in the second block. Thus the relative tail
vanishes as the sieve cutoff grows after the smallest radius.

On \(G(v)=G(v')\) a line with nonzero values must be a graph
of a linear symmetry, since the two projections have rank two
by separability and injectivity of the joint parametrization.
Nonrational graphs have at most one rational point each by
conjugation. The surface is smooth by the binary gradient criterion.
Off its lines the auxiliary polynomial of \cite[Theorem 5.2]{ps18}
at relative height \(O(Y_i)\) has degree \(O(Y_i^{3/4})\).
The curve degrees \(e\) in the intersection sum to \(O(Y_i^{3/4})\).
Components not defined over \(K\) cost \(O(Y_i^{3/2})\) points
by intersections with conjugates. For the others
\cite[Theorem 1]{bck18} gives
\(O_K(e^2Y_i^{2/e}\log^{12}(2Y_i))\) per component, using
absolute height \(O(Y_i^{1/d})\). Sum with \(e^2\le7e\) through
degree seven and \(Y_i^{2/e}\le Y_i^{1/4}\) above it. The total
is \(o(Y_i^2)\). Each projective point costs boundedly many lifts
by the unit argument. This discards repeated fields with negligible
relative error.

Consequently the count is a fixed positive constant times
\(\prod_i((tZ_i)^{1/2}-Z_i^{1/2})\) asymptotically as
\(\min Z_i\to\infty\), with a constant depending on the congruences,
cone and sieve densities but independent of \(t\). The same product
bounds the unsieved mass up to a factor depending on \(t\).
For total product at most \(D\), sum the boxes with \(Z_i=t^{j_i}\).
At fixed sum \(j\) of indices, bounded or repeated indices cost
\(O_{t,l}((1+j)^{l-2} t^{j/2})\) for \(l\ge2\), with bounded
indices here restricted by any fixed cutoff. For \(l=1\) bounded
indices contribute \(O(1)\). The remaining boxes squeeze the
integral of \(\prod_i d(z_i^{1/2})\) over the ordered region
between product bounds \(D/t^l\) and \(Dt^l\), up to the
negligible boundary just described. Substitution of \(\log z_i\)
gives the integral
\[
 \frac{2^{-l}}{l!(l-1)!}\int_0^{\log D} e^{v/2}v^{l-1}\,dv
 \sim\frac{2^{1-l}D^{1/2}(\log D)^{l-1}}{l!(l-1)!}.
\]
Let \(t\downarrow1\). Since the absolute discriminant of the varying
field \(L_0\) is a fixed multiple of \((\prod z_i)^{2^{l-1}}\)
by tame inertia and the fixed local data, this proves the required
asymptotic for \(L_0\). Its evaluation kernel is exactly \(B(P_0)\)
by the forced rows and the root test.

On the double cover the map \(Q_0\mapsto 2Q_0-P_0\) changes sign under the involution and is nonconstant. By Northcott there are only finitely many torsion images of bounded degree. Discard their finitely many directions, which contribute boundedly many primitive pairs in each block. Every nonzero endomorphism is an isogeny, giving the stated contribution in each independent character space.

The compositum \(L=L_0J_0\) has independent inertia from the disjoint supports. Its kernel is \(B(P_0)\cap B=B\) in the proper subspace case and \(B(P_0)\) otherwise. When \(J_0\ne K\), the inertia at its ramified primes generates exactly \(\Gal(L/L_0)\), so \(L_0\) is recovered from \(L\). There is no multiplicity loss. At the varying primes the discriminant exponents are multiplied by \([J_0:K]\), and all other discriminant factors are constant. The asymptotic follows by substituting a constant times \(X^{1/[J_0:K]}\) for the discriminant bound for \(L_0\). Finally \(\ker\bar E=\rho(B)\) for evaluation modulo \(E(U)\), since one can divide a representative with unit image by a global unit. Lemma~\ref{power9} proves all stated group data.
\end{proof}

\begin{corollary}[Range of the kernel for the double covers]\label{four9}
Let \(H\subset S_4\) be the permutation group on \(\Omega\), let \(F_0\) be its splitting field, and let \(H_*\) be the subgroup generated by the point stabilizers. Then \(B(P_0)\) consists exactly of the quadratic characters of \(H/H_*\) whose corresponding square classes are virtual. In particular
\[
 \dim B(P_0)\le2,\qquad A_0(K)[2]=0\ \Longrightarrow\ B(P_0)=0 .
\]
If the two-torsion is rational, the candidates are all quadratic subextensions of \(F_0/K\), subject only to virtuality, together with the trivial class.
\end{corollary}
\begin{proof}
The stabilizers are permuted by conjugation, so \(H_*\) is normal. Its fixed field is the intersection of the four root fields. A square class dies in every field exactly when its radical belongs to that intersection. The intersection has degree at most four, giving the dimension bound. The linear part of the affine action on the four halves is the action on \(A_0[2]\). If there is no rational nonzero two-torsion, the image on the three nonzero vectors is transitive and has order divisible by three. A nontransitive action on four letters with order divisible by three has a fixed point. In the transitive case \(12\mid |H|\), so \(H=A_4\) or \(S_4\). In both, the point stabilizers generate the group (three-cycles or transpositions, respectively). With rational two-torsion the action is by translations and every point stabilizer is trivial.
\end{proof}

This classifies the available kernels for the stated construction, by taking the union of the subspaces allowed in Proposition~\ref{cut9} over the finite quotient \(A_0(K)/2A_0(K)\). It does not exclude other constructions, including higher-genus sources of rank. In particular the fixed-\(n\) distribution of Theorem~\ref{law9} is not asserted for this elliptic family.

\section{Prescribed subfields and fixed ramification counts}\label{seedproof10}

\begin{proof}[Proof of Theorem~\ref{seed10}]
Since the inertia of \(F_\star/K\) spans, \(F_\star\cap\mathcal H_K=K\). In the counting argument of Lemma~\ref{count9} fix the projection to
\(\F_p^{a_\star}\oplus C/C_0\) to be the maps giving \(F_\star\) and \(\mathcal H_0\), respectively. They are jointly onto. The remaining coordinate is valued in \(\F_p^t\). Order the old primes first and write the two inertia blocks and the evaluation matrix as
\[
 P=\begin{pmatrix}P_\star&0\\ A&D\end{pmatrix},
 \qquad E=\binom{E_\star}{E_1}.
\]
The bottom blocks have \(t\) rows. In particular \(P_\star E_\star=0\). Lemma~\ref{count9} gives \(p^{tf}\) extensions of the bottom coordinate exactly when
\[
 AE_\star+DE_1=0.
\]
The full inertia rank must be \(r\), as an additional unramified direction is forbidden. Thus after reduction modulo \(J_1=\im D\), the map induced by \(A\) on \(\ker P_\star\) must be onto \(\F_p^t/J_1\). All new columns must be nonzero. Automorphisms preserving the two fixed projections act freely on the surjections. Their bottom block is an arbitrary invertible endomorphism of \(\F_p^t\) and an arbitrary homomorphism from the fixed target, giving the divisor \(p^{t(m-t)}|\GL_t(\F_p)|\). Conversely two surjections with the same field differ by exactly one of these automorphisms, by factoring through their common kernel.

There are \(\genfrac{[}{]}{0pt}{}{t}{\lambda}_p g_{\nu,\lambda}\) choices of \(D\) with the prescribed span dimension, by first choosing \(J_1\). The map of \(A\) into the quotient must vanish on \(\im E_\star\). Its restriction therefore gives a surjection
\[
 \ker P_\star/\im E_\star\longrightarrow\F_p^t/J_1.
\]
The source dimension is \(n_\star-a_\star-d_\star\), the target dimension is \(c\), and selecting independent rows gives the product in \(M_\lambda\). On a complement of \(\ker P_\star\) there are \(p^{a_\star c}\) choices. Lifting the whole map then gives \(p^{\lambda n_\star}\) possibilities. This proves the dimension restrictions and the claimed matrix count.

For each such choice take a linear right inverse \(s_1:J_1\to\F_p^\nu\) of \(D\) onto its image. Every solution has the form
\[
 E_1=-s_1AE_\star+Z_1,\qquad Z_1:V\to\ker D .
\]
There are \(p^{(\nu-\lambda)d}\) choices. The kernel of the stacked matrix is precisely the kernel of \(Z_1|_{V_\star}\). Every restriction has the same number of extensions. To compute the powers of the group, note that a class in \(C[p]\) lifts to a virtual unit whose evaluation belongs to \(E(U)\) exactly when the class is in \(\rho(\ker E)\). Indeed one can subtract the appropriate unit. Hence the dimensions in Lemma~\ref{power9} are exactly those stated, with the filtration taken in \(C_0\).

It remains to justify that these formal counts have equal weights. For the new primes the simultaneous rescaling of an evaluation row and the inverse rescaling of its inertia column preserve the equations, the rank stratum and the kernel. Thus, just as in Theorem~\ref{law9}, each ordered evaluation matrix has weight \((hp^d)^{-\nu}\) after averaging the coordinates. Lemmas~\ref{rows9} and~\ref{landau9} apply with the old primes excluded. The fixed product of their norms changes \(Y\) to \(Y_\star\). Dividing the ordered count by \(\nu!\), and multiplying by the number of solutions for \(E_1\) and by the extension and automorphism factors above, gives the assertion. The product estimate is positive for every allowable matrix orbit, proving sufficiency including the case of a zero-dimensional kernel target.
\end{proof}

The spanning assumption on the fixed subfield loses no generality if it is split at real places, unramified on \(\Sigma\), and its unramified part is compatible. Indeed, given an elementary abelian field \(F'/K\) with ordinary unramified part \(H'\), the necessary condition is \(H'\subseteq\mathcal H_0\). Choose a complement of the inertia span in \(\Gal(F'/K)\) and let \(F_\star\) be its fixed field. Then \(F'=F_\star H'\), with the same finite ramification as \(F_\star\), so the containment conditions agree. If the field is entirely unramified the condition is vacuous once \(H'\subseteq\mathcal H_0\). If \(a_\star=r\) there can be no new ramified prime.

\begin{corollary}[Simultaneous elliptic rank growth and a fixed number of primes]\label{fixcurve10}
Let \(A_0,K,P_0,l,B\) be as in Proposition~\ref{cut9}. Put \(a_\star=l\) when \(B=B(P_0)\) and \(a_\star=l+1\) otherwise. For every \(m\ge r>a_\star\) and every admissible \(C_0\) there is an integer \(n_\star\) such that, for each fixed
\[
 n\ge n_\star+r-a_\star,
\]
infinitely many fields with these parameters have joint kernel \(B\) and
\[
 \rk A_0(L)-\rk A_0(K)\ge l\,\rk_{\Z}\operatorname{End}_K(A_0).
\]
Their genus group is the one prescribed by Theorem~\ref{seed10}. A subfamily has the asymptotic in that theorem for \(\lambda=t\), multiplied by \(2^{-(\nu-t)\dim B}\).
\end{corollary}
\begin{proof}
Fix one field furnished by Proposition~\ref{cut9} and let \(n_\star\) be its ramified count. Now \(V_\star=B\). In the full new inertia stratum the desired restriction is the zero map. Its probability is the reciprocal of the number of linear maps out of \(B\). Rank cannot decrease upon extension. An additional finite set can be excluded for the new primes without affecting the asymptotic.
\end{proof}

For example, choosing \(l=m-1,\ r=m,\ B=B(P_0)\) gives a gain of at least \(m-1\) on \emph{every} elliptic curve for \(m\ge2\) and all sufficiently large fixed \(n\). The threshold here depends on one chosen field. Neither uniformity in that threshold nor rank growth outside the prescribed subfield is part of this conclusion.

\subsection{Characters unramified at the old primes}\label{new19}
In Theorem~\ref{seed10} let \(I_\star(L)\subseteq\Gal(L/K)\)
be the span of inertia at the primes of \(T_\star\) in the
\emph{larger} field. A character in this subsection is an
additive homomorphism to \(\F_p\). Put
\[
 k(L)=\dim\big(I_\star(L)^\perp/X_{\rm unr}\big),
\]
where the perpendicular denotes the annihilator in the character
space and \(X_{\rm unr}\) consists of characters unramified at all
finite places. Thus \(\dim X_{\rm unr}=m-r\).
Every representative of a nonzero class in this quotient is
ramified at some new prime. These characters need not exhaust
the characters outside the prescribed field.

\begin{proposition}[Rank at the old primes]\label{oldrank19}
In any admissible stratum of Theorem~\ref{seed10} set
\[
 c=t-\lambda,\qquad s=n_\star-a_\star-c .
\]
Let \(J\) be the rank of a uniform \(\lambda\times s\) matrix
over \(\F_p\), with the empty matrix of rank zero. The limiting
law of \(k(L)\) is that of \(\lambda-J\), independently of the
evaluation kernel. More precisely, for each possible kernel
\(B\subseteq V_\star\) and \(0\le j\le\min(\lambda,s)\), multiply
the stratum main term by its kernel probability and by
\[
 R_j=p^{-\lambda s}
        \prod_{i=0}^{j-1}
          \frac{(p^\lambda-p^i)(p^s-p^i)}{p^j-p^i}
\]
to count \(k(L)=\lambda-j\) at \(B\), up to a relative \(o(1)\).
This remains uniform with the base, prime, exclusions and prescribed
field fixed, \(Y_\star\to\infty\) and
\(\nu=o(\log\log Y_\star)\).
\end{proposition}
\begin{proof}
Use the two blocks \(A,D\) and \(J_1=\im D\) in the proof
of Theorem~\ref{seed10}. Fix \(D\) and the reduction of \(A\)
modulo \(J_1\). The latter restricts to a surjection on
\(\ker P_\star\) with target of dimension \(c\). Its kernel
there is a space \(S\) of dimension \(s\) containing
\(\im E_\star\). Lifts of \(A\) differ by arbitrary maps
to \(J_1\). Restricting to \(S\) therefore gives each map
\(S\to J_1\) equally often, by extension from a basis. If this
map has rank \(j\), the rank of \(A|_{\ker P_\star}\) is \(c+j\)
by projection and the dimension formula. Consequently
\[
 \dim I_\star(L)=a_\star+c+j,\qquad
 k(L)=r-a_\star-c-j=\lambda-j .
\]
Counting rank \(j\) maps by factoring through \(\F_p^j\) as
a surjection followed by an injection and dividing by
\(|\GL_j(\F_p)|\) gives \(R_j\).

For every lift, the equation for \(E_1\) is solvable since
\(\im E_\star\subseteq S\). Every choice on \(V_\star\) with
values in \(\ker D\) has the same number of completions on
a complement, independent of the lift. The full evaluation
kernel is exactly the kernel of this restriction. This proves
independence in the finite count. Both invariants are unchanged
by row rescaling and the inverse column rescaling, so the
passage to primes is as in Theorem~\ref{seed10}. For the
uniform range use Lemma~\ref{color11} below. Its Euler factor
tends uniformly to one since every color count divided by
\(\log\log Y_\star\) tends uniformly to zero. The error holds
before summation, hence is relative even on each rare joint
event. No independence after Euler correction is used.
\end{proof}

\subsection{Simultaneous rank from the new primes}\label{tworanks19}
Here \(K=\Q\), \(p=2\), so \(r=m\), \(V=U=\langle[-1]\rangle\).
Consider
\[
 A_{37}:\ y^2+y=x^3-x,\qquad A_{243}:\ y^2+y=x^3-1 .
\]
Use the set \(\mathcal P\) of primes \(\ell\) outside
\(\{2,3,7,23,37\}\cup\Sigma\) at which both
\(X^3-4X+2\) and \(X^3-6\) are irreducible modulo \(\ell\)
and which split in both \(\Q(\sqrt{-7})\) and \(\Q(\sqrt{-23})\).
In the presence of a prescribed field exclude its ramified primes
from the list of \emph{new} primes. Membership tests on old primes
below use \(\mathcal P\) before this last exclusion.

\begin{lemma}[A simultaneous family of twists]\label{twist19}
The two residue classes modulo four each contribute density
\(1/72\) among all primes to \(\mathcal P\). For each positive
squarefree \(b_0\equiv1\bmod4\) supported there, including
\(b_0=1\), the quadratic twists of both curves by \(b_0\)
have algebraic and analytic rank one over \(\Q\).
\end{lemma}
\begin{proof}
The cubics are Eisenstein at two, with discriminants \(148\)
and \(-972\). The Galois groups are \(S_3\), with different
quadratic fields of square classes \(37,-3\). Their Galois
closures are disjoint since any nontrivial common quotient
would have a quotient of order two. The maximal abelian
subfield of the compositum is thus generated by these two
quadratic fields. The three further square classes
\(-7,-23,-1\) are independent modulo the first two by valuations
and signs. Chebotarev gives \((2/6)^2/8=1/72\) for each of
the two choices of Frobenius on \(\Q(i)\), where \(i^2=-1\),
with splitting in the other two quadratic fields.

The rank input is the theorem of Kriz and Li
\cite[Definition~4.1, Theorem~4.3, Examples~6.1 and~6.2,
Table~1 and Remark~6.3]{kl19}. The curves are respectively
\(37\mathrm a1\) and \(243\mathrm a1\) in Cremona's notation
\cite{ec19}. They have rank one, and the nonvanishing condition
\textup{(F)} in that theorem is the computation in their
Table~1 with auxiliary discriminants \(-7\) and \(-23\),
respectively. In each pair two and the unique bad prime split
in the auxiliary field, by the quadratic residue test.
Twice the abscissae of nonzero points of order two are exactly
the roots of the displayed cubics, as follows on setting
\(y=-1/2\). Thus there is no rational two-torsion and the
specified primes act by three-cycles. The parameter \(b_0\)
satisfies their signed-product condition since an even number
of its prime factors are \(3\bmod4\).
Finally each of the two cubic discriminants is square modulo
each \(\ell\) under consideration because a three-cycle is
even. By quadratic reciprocity
\[
 (\ell/37)=(37/\ell)=1,\qquad
 (\ell/3)=(-3/\ell)=1 .
\]
Hence the quadratic character of \(b_0\) takes value one at
both \(-37\) and \(-243\), using also positivity. Parts (2)
and (3) of the cited theorem give both ranks.
\end{proof}

\begin{proposition}[Rank gained outside an arbitrary prescribed field]\label{rankgain19}
In Proposition~\ref{oldrank19} require only the new ramified primes
to belong to \(\mathcal P\). Multiply every joint main term there
by \(36^{-\nu}\), with the same uniform relative error. For both
curves \(A=A_{37},A_{243}\), every field in the restricted family
satisfies
\[
        \rk A(L)-\rk A(F_\star)\ge 2^{k(L)}-1 .
\]
In particular for every compatible genus group in a stratum,
the proportion of the unrestricted stratum with that genus group
which meets the prime restriction and has \(k(L)=\lambda\) is
\[
                 (1+o(1))36^{-\nu}2^{-\lambda s}.
\]
If the old primes also belong to \(\mathcal P\), then
\(\rk A(L)=2^m\) and \(\rk A(F_\star)=2^{a_\star}\).
\end{proposition}
\begin{proof}
The two possible evaluation rows record whether \(-1\) is a
square modulo the prime. Each previously had density \(1/2\)
and now has density \(1/72\). This gives the factor \(36^{-\nu}\)
by the ordered product estimate. The proof for growing \(\nu\)
is identical using Lemma~\ref{color11} on these two fixed
Chebotarev sets. Conditioning on a genus group amounts to
summing over compatible kernels. The probability \(R_0\) follows
by taking the zero matrix.

Identify additive characters with sign characters by
\(x\mapsto(-1)^x\). The rational vector space \(A(L)\otimes_\Z\Q\)
splits into their eigenspaces since commuting involutions are
simultaneously diagonalizable in characteristic zero. For the
character of a quadratic parameter \(b_0\), the eigenspace is
the rationalized group of the corresponding twist over \(\Q\).
Indeed the twist isomorphism over \(L\) identifies rational points
of the twist with the points transforming by that sign. This
passes to rational coefficients, since multiplying a rational
eigenvector by a denominator and then by the order of the finite
torsion subgroup produces such a point. The trivial character
gives the original rational points.

Every quadratic subfield is real and unramified at two.
Consequently it has a positive squarefree parameter congruent
to one modulo four, with prime factors precisely the finite
ramified primes of that subfield, by the quadratic discriminant
formula. Here \(X_{\rm unr}=0\). The \(2^{k(L)}-1\) nontrivial
characters annihilating the old inertia are thus supported on
new primes only. Each contributes dimension one by
Lemma~\ref{twist19}. None factors through \(F_\star\), since
the old inertia maps onto its Galois group. These dimensions
are additional to all the eigenspaces from \(F_\star\), giving
the inequality. When all primes pass the test the lemma applies
to every eigenspace in both fields.
\end{proof}

In particular to obtain \(t=m-a_\star\) independent quadratic
characters unramified at the old primes one needs at least
\(t\) new primes, because \(k(L)\le\lambda\le\nu\). This bound
is attained at \(\nu=\lambda=t\) and \(j=0\), with no test on
the old primes. In this case the rank gain is at least
\(2^t-1\) on each curve. The minimality here concerns the
specified character dimension.

\begin{corollary}[Both genus groups at full character rank]\label{noseed19}
With no prescribed field, require all the ramified primes to
belong to \(\mathcal P\). Every field in this family satisfies
\[
       \rk A_{37}(L)=\rk A_{243}(L)=2^m .
\]
For \(q=n-m\ge0\) put \(\pi_{q,0}=2^{-q}\), \(\pi_{q,1}=1-2^{-q}\).
For \(b\in\{0,1\}\) with \(b\le q\), the count for genus
group \(\Cyc_2^{q-b}\) is
\[
 (1+o(1))\,36^{-n}\pi_{q,b}\,\kappa\,
       \frac{Y(\log\log Y)^{n-1}}{(n-1)!\log Y}.
\]
This holds for \(Y\to\infty\), uniformly for \(m\le n\)
and \(n=o(\log\log Y)\). For fixed \(m,n\), within each
possible genus group at least the fraction \(36^{-n}\)
in the limit inferior therefore has both ranks \(2^m\).
For any fixed \(m\ge1\) and \(z\ge0\), the least number
of ramified primes giving genus group \(\Cyc_2^z\) and
these two ranks simultaneously is \(m+z\).
\end{corollary}
\begin{proof}
Apply the character argument to the full field. In
Theorem~\ref{law9} the only input vector of interest is
\([-1]\), with uniform image in \(\F_2^q\). Its vanishing
has probability \(2^{-q}\) and the two possibilities for
the rank \(b\) give the displayed groups by
Lemma~\ref{power9}. For the marked count every ordered row
matrix acquires the same factor \(36^{-n}\), as before.
The unmarked comparison gives the fraction for fixed \(m,n\).
Finally \(z=q-b\le n-m\) in every field under consideration.
At \(n=m+z\) take \(b=0\), for which the asymptotic has
positive leading coefficient.
\end{proof}

More generally the counting argument uses only two fixed
Chebotarev sets of equal density \(\delta>0\) in the two odd
classes modulo four. If a collection of curves has rank one
on all positive squarefree twists congruent to one modulo four
supported on their union, including the trivial twist, the same
conclusions hold simultaneously with \(1/36\) replaced by
\(2\delta\). The proof needs no independence between the rank
conditions on the different curves.

\section{A finite test of the law}
Take \(K=\Q(\sqrt{-5})\), \(p=2,\ m=r=2,\ n=3\), excluding primes above two and five. Here \(C=\Cyc_2\), \(U=\langle[-1]\rangle\) and \(V=\langle[-1],[2]\rangle\). Indeed the imaginary quadratic Minkowski bound is below three, the unique prime above two squares to \((2)\), and no integral element has norm two. The four maps to a one-dimensional space give the limiting probabilities
\[
 \Pr(\Gen=\Cyc_2)=1/2,\qquad
 \Pr(\Gen=\Cyc_4)=1/4,\qquad
 \Pr(\Gen=\Cyc_2^2)=1/4 .
\]
Here \(g_{3,2}=3^3-3=24\) and \(\kappa=1\).

As a separate test, bound each prime ideal norm by \(2^{27}\) rather than bounding their product. Write the symbols of \(-1,2\) as bits with negative sign one. Let \(N_0\) count row \(00\) and \(N_w\) count each other row \(w\). The zero evaluation matrix contributes \(16\binom{N_0}{3}\) fields. A rank-one evaluation requires a single nonzero type \(w\) appearing twice or three times. One occurrence would force a zero inertia column. For each allowed pattern the inertia map has prescribed kernel line and hence six choices, giving \(4(N_0\binom{N_w}{2}+\binom{N_w}{3})\) fields. Type \(01\) gives the cyclic group of order four, and \(10,11\) the order-two group. Higher evaluation ranks cannot occur. The individual norm cutoff and the product cutoff have the same limiting row weights by Chebotarev, although their counts differ.

The computed counts by row are \(1900459,1900864,1900808,1900938\) in binary order. The predicted proportions from the exact finite formula are as follows.
\begin{center}
\begin{tabular}{lrr}
\toprule
Group&Fields by the finite formula&Fraction\\
\midrule
\(\Cyc_2\)&36625768491577031884&0.50006269\\
\(\Cyc_4\)&18312689123535580032&0.25002868\\
\(\Cyc_2^2\)&18303896895330590544&0.24990864\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A fixed elliptic curve and an exact product cutoff}
Keep \(K=\Q(\sqrt{-5})\) and the same exclusions, but now set \(m=r=3,\ n=4\). Take the curve \(A_0:y^2=x(x-1)(x-(68/21)^2)\) of \cite[Corollary 7.3]{types} and \(F_\star=K(\sqrt{d_0})\), \(d_0=-1007=-19\cdot53\). Both rational primes are inert in \(K\), and \(d_0\equiv1\bmod8\). They give exactly two ramified prime ideals, with both evaluation rows zero because rational units are squares in their quadratic residue fields. The twist
\[
 y^2=x(x-441d_0)(x-4624d_0)
\]
has the rational point \((794682,2316498030)\). Its double has abscissa \(290736601/3025\). This excludes torsion, by the Nagell--Lutz integrality criterion after translating and scaling to a short integral model (the denominator at five persists). The twist gives a point in the negative eigenspace over \(F_\star/K\), proving a rank gain of at least one for every field counted below.

Here \(a_\star=1,\ t=\nu=2\). When \(\lambda=1\) there are \(24\) choices of the two bottom blocks, and when \(\lambda=2\) there are \(96\). Their common extension-to-automorphism ratio is \(1/6\). For a pair of new primes with rows \(w,w'\), rank one requires \(w=w'\), and rank two requires \(w=w'=0\). Hence a zero pair contributes twenty fields with group \(\Cyc_2^2\), a pair of rows \(01,01\) contributes four fields with group \(\Cyc_4\), and each other identical nonzero pair contributes four with group \(\Cyc_2\). The limiting proportions are therefore \(5/8,1/8,1/4\), respectively. The two ranks of new inertia have equal limiting weight.

For \(Y_\star=3\cdot 2^{26}\) the numbers of unordered pairs of distinct prime ideals with product of norms at most \(Y_\star\) and identical row \(00,01,10,11\), respectively, are
\[
 876302,\quad1181153,\quad2116715,\quad3064785.
\]
The resulting counts of fields with groups \(\Cyc_2^2,\Cyc_4,\Cyc_2\) are \(17526040,4724612,20726000\), respectively. This uses the product cutoff of the theorem. The difference from the limiting proportions is substantial. In particular the two primes of norm three both have row \(11\), and can be paired with primes of norm as large as \(2^{26}\). At a finite cutoff the small primes have a strong influence.

\section{Uniformity and the correction for the kernel}\label{uniformproof11}
We first work with any fixed finite collection of disjoint prime sets \(\mathcal P_c\) having positive densities \(\delta_c\) in the prime ideal theorem and finite reciprocal constants \(M_c\) as above. In our applications these properties follow from Chebotarev and Mertens' theorem for Chebotarev sets \cite{mert11}. Taking logarithms of the Mertens product gives the reciprocal expansion, since the terms of order at least two converge absolutely. Finite exclusions change only the constant. The formula defining \(\Psi\) remains unchanged with the new sets. It is continuous and bounded above and away from zero on compact subsets of the closed orthant, by convergence of the sum of inverse squared norms.

\begin{lemma}[Ordered colored primes in the logarithmic range]\label{color11}
For \(1\le N\le A L\) prescribe the color of each of \(N\) labeled slots, with \(n_c\) slots of color \(c\). The number of ordered tuples of distinct primes in these slots, with product of norms at most \(Y'\), is uniformly asymptotic to
\[
 N\frac{Y'}{\log Y'}L^{N-1}
       \left(\prod_c\delta_c^{n_c}\right)\Psi((n_c/L)_c).
\]
Partition the slots into a fixed number of blocks with sizes \(n_i'\). If \(n_i'/L\to a_i>0\) for every block, the vector of logarithms of the products by block, divided by \(\log Y'\), converges to the Dirichlet law of parameters \(a_i\). The one-block law is the mass at one.
\end{lemma}
\begin{proof}
Put \(T=\log Y'\). By compactness work along a sequence on which all \(n_c/L\to z_c\) and all block and color proportions on the scale \(L\) converge. In the count without blocks use just one block. Write \(a_i=\lim n_i^\prime/L\), allowing zero in the calculation of the total mass. Weight a tuple by the logarithm of its product, expanded as the sum over a distinguished slot \(j\). In the other slots independently sample primes through \(Y'\) with probabilities
\[
 (\Nm v\,H_c)^{-1},\qquad
 H_c=\sum_{v\in\mathcal P_c,\,\Nm v\le Y^\prime}(\Nm v)^{-1}=\delta_c L+M_c+o(1).
\]
Let \(S_i\) denote the sum of \(\log\Nm v/T\) in block \(i\) among these other slots, and \(S=\sum S_i\). Before imposing distinctness the \(S_i\) converge to independent nonnegative variables \(D_i\) with Laplace transforms
\[
 \mathbb E e^{-tD_i}=\exp\left(a_i\int_0^1\frac{e^{-tx}-1}{x}\,dx\right),\qquad t\ge0 .
\]
Indeed partial summation of the prime ideal theorem gives
\(\sum_{v\in\mathcal P_c,\,\Nm v\le Y'}(e^{-t\log\Nm v/T}-1)/\Nm v
\to\delta_c\int_0^1(e^{-tx}-1)\,dx/x\).
Below \((Y')^\epsilon\) use \(\sum\log\Nm v/\Nm v\ll\epsilon T+1\). Taking products gives the transform, since each increment is \(O(1/L)\) and deletion of one slot is immaterial.

For any fixed finite list of primes the occupation numbers converge jointly to independent Poisson variables of means \(x_c/\Nm v\), independent of the \(D_i\). In the preceding product, marking each such prime by \(s_v\in[0,1]\) adds \((s_v-1)e^{-t_i\log\Nm v/T}/(\Nm v H_c)\) in each matching slot. Their logarithmic increments sum in the limit to \(\sum_v(s_v-1)x_{c_v}/\Nm v\). The probability of any collision beyond norm \(B_1\) is \(O_A(\sum_{\Nm v>B_1}(\Nm v)^{-2})\) by a union bound over pairs. Thus distinctness among the other slots multiplies the limiting measure by
\(\prod_c\prod_{v\in\mathcal P_c}(1+x_c/\Nm v)e^{-x_c/\Nm v}\).

For parameter \(a>0\) let \(D\) have the preceding transform with coefficient \(a\). Its mass at zero is zero by taking \(t\to\infty\). Differentiating and applying uniqueness of Laplace transforms gives
\[
 x\,\Pr(D\in dx)=\big(\mathcal L(D)*a\,\mathbf 1_{[0,1]}dx\big)(dx).
\]
It has a density away from zero, and its distribution function \(F_D\) satisfies \(x F_D'(x)=a F_D(x)\) almost everywhere on \((0,1)\). Hence \(F_D(x)=C x^a\) there by absolute continuity on compact subintervals. Comparing Laplace transforms at infinity, using
\(\int_0^t(1-e^{-v})\,dv/v=\log t+\gamma+o(1)\), gives \(C=e^{-\gamma a}/\Gamma(1+a)\). Parameter zero gives mass one at zero. Thus \(D_{\rm tot}=\sum D_i\) has no atom at one and
\(\Pr(D_{\rm tot}<1)=e^{-\gamma a_0}/\Gamma(1+a_0)\).

For fixed other slots the remaining norm bound is \(Z=(Y')^{1-S}\). Sum the distinguished prime with weight \(\log\Nm v\). After division by \(Z\) the result is bounded, vanishes for \(S>1\), and tends uniformly to \(\delta_{c_j}\) on \(S\le1-\epsilon\). Excluding all already used primes there costs at most \(NT/(Y')^\epsilon\) after division. Moreover the range \(\Nm v<Z/T\) costs \(O(1/T)\), so a continuous test of the block coordinates sees a translation of size \(1-S+o(1)\) in the distinguished block. The strip at \(S=1\) is discarded by the no-atom property as \(\epsilon\downarrow0\). Returning to ordinary sums on the other slots multiplies this expectation by \(Y'\prod_{i\ne j} H_{c_i}\), with \(i\) now indexing slots. We have uniformly in \(j\)
\[
 \delta_{c_j}\prod_{i\ne j}H_{c_i}
 =(1+o(1))L^{N-1}\prod_c\delta_c^{n_c}\exp\big(\sum_c M_c x_c\big).
\]
Multiplying by the distinctness probability and the mass through one gives precisely the correction \(\Psi\). The possible distinguished block and color pairs form a fixed finite list, so summing these estimates costs no extra relative error.

For positive \(a_i\), the distinguished block is consequently \(i\) with limiting probability \(a_i/a_0\). On \(\sum x_i<1\) the joint density before translation is proportional to \(\prod x_i^{a_i-1}\). When block \(i\) is chosen, integrate its original coordinate from zero to its final value \(y_i=1-\sum_{j\ne i}x_j\). The factor \(y_i^{a_i}/a_i\) times \(a_i/a_0\) contributes the extra factor \(y_i/a_0\) relative to the common Dirichlet density. These factors sum to a constant. Normalization gives the asserted law.

Finally tuples with product at most \((Y')^{1-1/L}\) cost at most \((Y')^{1-1/L}\prod H_{c_i}\) even without weights by reciprocal summation. This is negligible relative to the claimed count since \(TL e^{-T/L}\to0\). Elsewhere the logarithmic weight is \(T(1+O(1/L))\). Division by \(T\) proves both statements. Compactness and positivity of \(\Psi\) give the stated uniform relative estimate, also when some color parameters tend to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uniform11}]
In the formal counts in Theorems~\ref{law9} and~\ref{seed10} each ordered row matrix previously received the common density weight \((hp^d)^{-N}\). By Lemma~\ref{color11} the weight now has the additional factor \(\Psi((n_c/L)_c)\) up to a uniform relative error tending to zero. Indeed the row-rescaling argument is unchanged, since \(\Psi\) is constant on each orbit. All counting weights are nonnegative. It remains to average the factor in the formal count conditional on \(B\), without dividing an absolute error by a small kernel probability.

Write \(D\) for the new inertia matrix in its image of dimension \(R'\), so it has full row rank and no zero columns. Without an old field use \(D=P\). The conditional formal law is obtained as follows.
\begin{enumerate}
\item Choose \(D\) uniformly among those matrices.
\item On \(V'\), choose a uniform map to \(\ker D\) with kernel \(B\). On a fixed complement of \(V'\) in \(V\), take an independent uniform map to \(\F_p^N\).
\end{enumerate}
For the first case this follows directly from \(PE=0\). In the second case, fixing \(D\), the lifts of the quotient part of \(A\) in the proof of Theorem~\ref{seed10} differ by all maps into \(\im D\). Since \(E_\star\) is injective on the chosen complement, \(AE_\star\) is uniform on maps from that complement to \(\im D\), independently of the restriction on \(V'\). Solving \(DE_1=-AE_\star\) uniformly proves the description. The number of choices on \(V'\) is constant in \(D\), even after fixing \(B\).

Suppose \(N\to\infty\). If \(R'\ge2\log_p N\), a uniform \((N-R')\)-plane avoids all coordinate vectors with probability \(1-O(Np^{-R'})\) by the union bound. Conditioning on this avoidance gives exactly the law of \(\ker D\), since every plane has equally many full-rank presentations. Before this conditioning, by invariance under \(\GL_N\), the injection of \(V'/B\) into this plane is a uniform injection into \(\F_p^N\). This differs by \(o(1)\) in total variation from a uniform map to \(\F_p^N\), by a union bound over the at most \(p^d-1\) nonzero vectors of the source. For the latter experiment the rows are independent uniform forms in the annihilator of \(B\).

If \(R'<2\log_p N\), fix any such \(D\). Start with the same independent uniform rows. Requiring the restriction on \(V'/B\) to land in \(\ker D\) costs probability \(p^{-R'\dim(V'/B)}\ge N^{-2d}\). Conditional on landing there, injectivity has probability \(1-o(1)\) since \(N-R'\to\infty\). For the initial independent rows the chance that a color fraction differs from \(\pi_c(B)\) by a fixed positive tolerance decays exponentially in \(N\), by the exponential moment bound for Bernoulli sums. It still tends to zero after this conditioning.

Thus in both cases the fractions concentrate at \(\boldsymbol\pi(B)\), uniformly since the base spaces and their possible subspaces form finite lists. Uniform continuity and positivity of \(\Psi\) on the compact parameter set prove the relative correction claimed. For bounded \(N\) both corrections tend to one directly. The exact kernel constraints are unchanged. This proves Theorem~\ref{uniform11}.
\end{proof}

\begin{corollary}[Joint correction at the logarithmic scale]\label{joint19}
Keep the fixed data in Proposition~\ref{oldrank19} but allow
\(1\le\nu\le A_{\rm lim}\log\log Y_\star\) for a fixed \(A_{\rm lim}>0\).
At \(j,B\) as there, form a random subspace \(H\subseteq V\)
as follows. Identify \(\im E_\star\) with a subspace of
\(\F_p^s\) by any injection \(\iota\). Choose a uniform rank
\(j\) map \(R:\F_p^s\to\F_p^\lambda\) and put
\(M=\ker(R\iota E_\star)\). On \(M\) take a uniform map
to \(\F_p^{\nu-\lambda}\) conditioned on its restriction to
\(V_\star\) having kernel \(B\). Let \(H\) be the kernel on
\(M\). Here \(\pi_c(H)\) is the proportion of forms in
the annihilator of \(H\) in \(V^*\) belonging to color \(c\),
also when \(H\) is not contained in \(V_\star\). Multiply the joint main term in the proposition by
\[
          \mathbb E\left[
              \Psi\left(\frac{\nu}{\log\log Y_\star}
                            \boldsymbol\pi(H)\right)\right].
\]
This gives a uniform relative asymptotic. For the prime
restriction of Proposition~\ref{rankgain19}, retain also
\(36^{-\nu}\) and use the two restricted sets with densities
\(1/72\) in \(\Psi\).
\end{corollary}
\begin{proof}
In the finite count \(R\) represents \(A|_S\), and \(M\)
is the kernel of \(AE_\star\). The choice of injection is
irrelevant by change of basis. The equation for \(E_1\)
implies \(\ker E_1\subseteq M\). Its restriction to \(M\)
is arbitrary into \(\ker D\), with equally many completions
by lifting on a complement. This gives exactly the stated
law of \(H=\ker E_1\) after conditioning. In particular the
distribution of \(D\), with image \(J_1\) fixed, remains
uniform among surjections onto \(J_1\) with no zero column,
even after fixing \(A\) and a possible \(H\). This follows
because the count of completions for each kernel depends on
\(D\) only through \(\dim\ker D\).

Put \(N=\nu\). For \(N\to\infty\), conditional on these data
the color fractions of the rows of \(E_1\) concentrate at
\(\boldsymbol\pi(H)\). To see this when
\(\lambda\ge2\log_p N\), temporarily allow zero columns of
\(D\). At most \(Np^{-\lambda}\) of the surjections as a
proportion have one, by the union bound on the kernel plane.
Before imposing that exclusion, simultaneous change of basis
by \(G\in\GL_N(\F_p)\) sends \((D,E_1)\) to
\((DG^{-1},GE_1)\), preserving every conditioned datum.
Thus \(E_1\) is uniform among injections of \(V/H\) into
\(\F_p^N\). A uniform map fails injectivity with probability
at most \(p^d p^{-N}\), and its rows are independent uniform
forms vanishing on \(H\). This proves concentration.

For \(\lambda<2\log_p N\) fix \(D\) as well. Starting with
the same independent rows on \(V/H\), the required equation
\(DE_1=-AE_\star\) has probability
\(p^{-\lambda\dim(V/H)}\ge N^{-2d}\).
Given this equation, a nonzero vector can be killed only in
\(M/H\), where its image is uniform on \(\ker D\). The chance
of failure of injectivity is therefore at most
\(p^d p^{-(N-\lambda)}=o(1)\). Exponentially small deviations
of the initial color fractions still have probability tending
to zero under both conditions. This proves the claim uniformly.
Lemma~\ref{color11}, uniform continuity and the positive
minimum of \(\Psi\) on the compact parameter range now give
the correction, just as in Theorem~\ref{uniform11}. Bounded
\(N\) gives correction tending uniformly to one. Row scaling
preserves \(H\), and the restricted two colors in the rational
case change only the densities and the Euler products.
\end{proof}

\subsection{Discrete small primes and continuous large primes}\label{movingproof12}
The following argument is useful when even a rare ordering or a single kernel must be preserved. The analytic field controlling the colors stays fixed. It is independent of the subfield prescribed in the counting problem.

\begin{lemma}[Relative estimate with ordered blocks]\label{hybrid12}
Use the definition of \(\mathcal I\) with any fixed disjoint prime colors given by unions of Frobenius classes in a fixed finite Galois extension, up to fixed finite changes. For block sizes \(m_i\), put \(b_i=\max_{j\le i}m_j\) and \(M=\sum_i b_i\). Suppose
\[
 |\mathcal D|\le e^{T^\alpha/2},\qquad
 N\log(2T)=o(T^{\alpha/2}),\qquad \limsup MT^{\alpha-1}<1.
\]
Uniformly for every assignment of colors and every such ordered partition, the number of labeled tuples of distinct permitted primes meeting the product and strict order tests is
\(\mathcal I(1+O(\exp(-c_0 T^{\alpha/2})))\)
for a constant \(c_0>0\) depending on the fixed data.
\end{lemma}
\begin{proof}
By effective Chebotarev for a fixed extension \cite[Theorem 1.1]{tz12}, the prime count through \(x\) in each color is
\(\delta_c\operatorname{Li}(x)+O(xe^{-c_1\sqrt{\log x}})\)
for a common \(c_1>0\). A possible exceptional real zero for this fixed field is strictly below one, and its term is absorbed by decreasing \(c_1\). This use of the theorem needs no effective bound uniform in the color field.

First allow repetitions among slots above \(W\). Weighted by inverse norm, each slot has total mass \(O(\log(2T))\), by partial summation, for either type of measure. A repeated large ideal in two discrete prime slots contributes at most
\[
 Y' \sum_{\Nm v>W}(\Nm v)^{-2}
       (C\log(2T))^{N-2}
 \ll Y' W^{-1}(C\log(2T))^{N-2}
\]
to the unrestricted count, since the reciprocal product multiplied by \(Y'\) is at least one and there are \(O_K(x)\) ideals through \(x\). This error is summed over at most \(N^2\) pairs, or omitted when \(N=1\).

Now replace the large-prime measure in one slot at a time. After all other coordinates have been fixed with product \(R\), the allowed large values form an interval contained in \((W,Y'/R]\), possibly empty. Indeed the two neighbor comparisons impose a lower and an upper endpoint. All comparisons not involving the current block are unchanged. Open endpoints and equality of prime norms are harmless since at most \([K:\Q]\) prime ideals have any one norm. On a nonempty interval both endpoint errors and the cost of the deleted primes are bounded in total by
\[
 C(Y'/R)\exp(-c_2 T^{\alpha/2})
\]
for a fixed \(c_2>0\), since \(Y'/R\ge W\). Integrating over the other slots costs at most the product of their reciprocal masses. The disjointness condition among small primes remains exact. Thus the total absolute error is
\(O(Y'\exp(-c_3T^{\alpha/2}))\)
for some \(c_3>0\), by the bound on \(N\).

We need a lower bound with the order imposed. Choose a fixed \(\rho\) strictly between \(\limsup MT^{\alpha-1}\) and one. Give each slot of block \(i\) target logarithm
\[
 y_i=\frac{T}{m_i}\left(\rho\,\frac{b_i}{M}+(1-\rho)\frac{2i}{t(t+1)}\right).
\]
The total is \(T\) and each target is at least \(\rho T/M\), exceeding \(T^\alpha\) by a fixed positive proportion eventually. Use the all-continuous part, restricting each log variable to \([y_i-1/(2N),y_i]\). The total lies between \(T-1/2\) and \(T\). The adjacent target block sums differ by at least \(2(1-\rho)T/(t(t+1))\), tending to infinity since \(t\le N=o(T^{\alpha/2})\) and \(\alpha<1\). Hence the strict order holds. Changing to log variables yields
\[
 \mathcal I\ge Y'e^{-1/2}
   \left(\frac{\min_c\delta_c}{2NT}\right)^N.
\]
The logarithm of the loss is \(O(N\log(2T))=o(T^{\alpha/2})\). Division proves the relative assertion with a smaller constant. In particular there is no division by an uncontrolled ordering probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{moving12}]
Apply Lemma~\ref{hybrid12} to one block. The allowed colors arise from the fixed extension of Lemma~\ref{rows9}. The old field is imposed by the fixed projection in the proof of Theorem~\ref{seed10}, so its splitting field is not added to the Chebotarev data. An old prime is removed from the new slots and its cost is already divided out of \(Y'\). All finite matrix counts in that proof are exact for each current choice of parameters. In particular the product equation, row rescaling and the free automorphism action do not involve a limit.

For a prescribed color \(c\) the uniform rescaling assigns equal weight to each row in its orbit, including the unique zero row in the zero orbit. Its mass per row in the uncorrected count is \(\delta_c/|c|=1/(hp^d)\). The old baseline for the ordered tuple before dividing by orbit sizes is \(N(Y'/T)(\log T)^{N-1}\prod_c\delta_c^{n_c}\). Replace it by the integral of the lemma. The replacement ratio is invariant under row rescaling and permutations. Thus division by \(N!\), the number of inertia lifts, and the automorphism divisor are unchanged. Restricting first to the given kernel gives exactly the expectation in the statement by the two-step experiment of Theorem~\ref{uniform11}. All its weights are nonnegative. The relative error is preserved on averaging even if the kernel has very small probability. This proves Theorem~\ref{moving12}.
\end{proof}

\begin{corollary}[Scalar correction for a moving set]\label{smallmass12}
Let the colors, \(M_c\) and \(\Psi\) in this corollary be computed before the varying deletions but after fixed exclusions. Keep the hypotheses of Theorem~\ref{moving12}, with \(N\le A L\) and \(L=\log T\). Suppose in addition that
\[
 D_1=\sum_{v\in\mathcal D}1/\Nm v=o(\sqrt L).
\]
Put \(x_c^*=N\pi_c(B)/(L\delta_c)\). The answer for kernel \(B\) is
\[
 (1+o(1))\,C_B\Psi((N/L)\boldsymbol\pi(B))
 \prod_{c}\prod_{v\in\mathcal D\cap\mathcal P_c}
 (1+x_c^*/\Nm v)^{-1}.
\]
\end{corollary}
\begin{proof}
For a specified color array write \(x_c=n_c/(L\delta_c)\). In Lemma~\ref{color11} subtract the deleted reciprocal mass \(d_c\) of each color from \(H_c\), up to \(o(1)\) since deleted primes above \(Y'\) contribute \(O(|\mathcal D|/Y')\). The logarithmic expansion of the product changes by \(-\sum_c x_c d_c+o(1)\), with quadratic error \(O((1+D_1)^2/L)\), uniformly in the distinguished slot. The Laplace increments before division by \(H_c\) change by \(o(1)\). Indeed below \(W\) use \(\sum_{\Nm v\le W}\log\Nm v/\Nm v\ll1+\log W\) and divide by \(T\). Above \(W\) use \(|\mathcal D|/W\). The estimate for the distinguished prime on any fixed interior interval survives by \(|\mathcal D|T/(Y')^\epsilon=o(1)\). For finite-prime occupancy stabilize the deletion indicators on a subsequence, then let the finite cutoff increase, using the same summable collision bound. The collision product thus loses precisely the factors at deleted primes, up to \(1+o(1)\). Combining with the exponential change leaves the reciprocal factors in the statement with \(x_c\) in place of \(x_c^*\). This argument gives relative precision since the possibly small exponential has been kept outside the probability calculation.

For clarity we justify averaging even when the deletion product tends to zero. The logarithm of the full correction changes by at most
\[
 C(1+D_1)L^{-1}\sum_c|n_c-N\pi_c(B)| .
\]
This follows by bounded logarithmic derivatives of \(\Psi\) on the compact box (the infinite product has summable quadratic tails) and by differentiating each deletion factor. For bounded \(N\) this tends to zero. For \(N\to\infty\), under the conditional experiment the sum of deviations divided by \(\sqrt N\) has uniformly bounded exponential moments of every fixed order. Indeed for \(R'\ge2\log_p N\) the experiment before the two conditionings in Theorem~\ref{uniform11} has independent uniform rows in the annihilator, and the two success probabilities tend to one. In the smaller-rank case fix \(D\) and solve for the \(R'\) pivot rows of the restriction to \(V'/B\). Its other rows are independent uniform before imposing injectivity, whose probability tends to one. The unrestricted complement rows remain independent. The pivot rows change each centered count by at most \(R'=O(\log N)\). For independent rows the exponential bound follows by multiplying the centered Bernoulli moment generating functions, each \(1+O_\lambda(1/N)\) at arguments \(\pm\lambda/\sqrt N\), and using H\"older over the fixed colors. Conditioning costs only a bounded factor. Since \((1+D_1)\sqrt N/L=o(1)\), the ratio of corrections tends to one in mean by this exponential bound. This proves the corollary.
\end{proof}
For instance, the extra mass hypothesis holds if \(|\mathcal D|\le T^a\) for any fixed \(a>0\). Sum up to \(T^{a+1}\) by the reciprocal prime estimate and bound the rest by \(1/T\). This allows moving prescribed subfields whose discriminants need not be bounded.

\subsection{Uniform estimates with the exceptional term}\label{varyproof13}
The analytic step works for general colors, before imposing a
virtual-unit interpretation.

\begin{lemma}[Uniform substitution]\label{subst13}
Let \(E/K\) be finite Galois, varying with \(Y'\), and take any
disjoint nonempty unions of conjugacy classes as colors of unramified
prime ideals. Use the slots, strict order and maxima \(b_i,M\) of
Lemma~\ref{hybrid12}. Assume the hypotheses of
Theorem~\ref{vary13} on \(T,N,\mathcal D,E\), with \(M\)
in place of \(N\) only in the limsup condition. Then the ordered labeled count is
\(\mathcal I^{\rm exc}(1+O(\exp(-c_1H_E)))\).
\end{lemma}
\begin{proof}
Write \(D=d_E,\ H=H_E\) locally. Then \(H\to\infty\),
\(T^\alpha/B_E\to\infty\), and
\(\log(2TD/\kappa_E)=o(H)\). In particular the lower bound on \(x\)
in \cite[Theorem 1.1]{tz12} holds throughout \(x\ge W\).
There the theorem gives the prime count for a class \(C\)
with main term
\[
 \frac{|C|}{|\Gal(E/K)|}
   \big(\operatorname{Li}(x)-\theta_C\operatorname{Li}(x^{\beta_E})\big)
\]
and absolute error \(O(x\, |C|\, e^{-cH}/|\Gal(E/K)|)\).
Here and below the positive absolute constant \(c\) may decrease.
The correction is omitted in the zero-free case. For \(E=\Q\)
use the ordinary prime number theorem with the classical
zero-free-region error. Differentiation gives exactly the indicated
density. The absolute error summed over any one union is
\(O(xe^{-cH})\). At the endpoints of a large-slot interval the
cost of deleted primes and the ambiguity of an open endpoint
are at most \(e^{T^\alpha/2}+D\), also \(O(xe^{-cH})\).

The sum of reciprocal norms of all prime ideals of the base up to
\(e^T\) is \(O(D\log(2T))\), by comparison with the rational primes,
since at most \(D\) places lie above each one. For the continuous
measure the same bound follows by integration. A repeated large
ideal costs a reciprocal second moment at most
\(D\sum_{m>W}m^{-2}\ll D/W\), since at most \(D\) prime ideals
can have any given integral norm. The replacement by intervals
in Lemma~\ref{hybrid12} therefore gives total absolute error
\[
 \ll Y' (1+N)^2(1+D)(1+C D\log(2T))^N e^{-cH}
 \ll Y'e^{-c'H}.
\]
This accounts for repeated large primes before replacing the
measures. Distinctness of the discrete small primes is preserved.

All continuous density coefficients are between \(\kappa_E/D\) and
\(2\), because each color contains a whole nonempty class. Use
the box of Lemma~\ref{hybrid12} with
\(\limsup M T^{\alpha-1}<\rho<1\).
Indeed \(N=o(T^{\alpha/2})\), so adjacent target sums are separated
by a quantity tending to infinity. Changing variables to logarithms
gives
\[
 \mathcal I^{\rm exc}\ge Y'e^{-1/2}
                 \left(\frac{\kappa_E}{2NDT}\right)^N .
\]
Its loss in the logarithm is \(o(H)\). Division proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{vary13}]
For the alternative condition use \cite[(1.4) and (1.7)]{tz12},
which in particular gives
\(1-\beta_E\gg(D_E^{1/d_E}+d_E^{d_E}\log D_E)^{-1}\)
for the possible exceptional zero. Thus
\(-\log\kappa_E\ll B_E\), since \(1-e^{-y}\gg\min(y,1)\) for
\(y>0\). This proves sufficiency without assuming that a zero
is absent. If \(B_E\ll T^\xi\) then \(d_E\ll T^\xi\) and
\(H_E\gg T^{(\alpha-\xi)/2}\). Compare \(\omega+\xi\)
with \((\alpha-\xi)/2\).

Apply Lemma~\ref{subst13} with one block, so \(M=N\).
The preimages of the row orbits in the larger Galois group
have the same proportions \(\delta_c\) as before by surjectivity
of restriction. At each parameter value the lifts, stabilizers and
kernel experiment in the proof of Theorem~\ref{moving12} are finite
identities. The normalizing factors there use the current \(h,p,d\)
and the unmodified proportions \(\delta_c\). In particular the
correction for the exceptional zero stays inside the integral,
before averaging. Rescaling a row preserves its color and
the integral. Summing the uniform relative inequalities with
these nonnegative weights preserves the error independently
of the number of kernels or their probabilities.
\end{proof}

\subsection{Local comparison and the ordered boundary}\label{cellproof14}
\begin{proof}[Proof of Theorem~\ref{cells14}]
We work with logarithms of norms. Write \(\lambda=1-\beta_E\)
when the exceptional zero is present. For one conjugacy class
define its density in the logarithmic coordinate \(y\) by
\[
 f_C(y)=\frac{|C|}{|\Gal(E/K)|}
            \frac{e^y}{y}\big(1-\theta_C e^{-\lambda y}\big),
\]
with the same omission convention as before. A color density
\(f_c\) is their sum. For \(y\ge U_0\) and \(U_0\) large,
\[
 \left|(\log f_c)'(y)\right|\le 3.
\]
For the minus sign use
\(\lambda/(\exp(\lambda y)-1)\le1/y\). For the plus sign
the derivative of the logarithm of the last factor is bounded
by \(\lambda\le1\). Positive sums preserve the bound.

\smallskip\noindent\emph{Mass of one cell.}
For \(U_0\le y\le T+1\) the prime count in this color through
\(e^y\), before the extra deletions, has absolute error
\[
 O(f_c(y)e^{-aH_*})
\]
for an absolute \(a>0\), relative to the sum of the logarithmic
integral expressions in Theorem~\ref{vary13}. To justify the
factor \(f_c(y)\), apply the \emph{relative} version of
\cite[Theorem 1.1]{tz12} to each class. The threshold is
met since \(U_0/B_E\to\infty\). For \(\theta_C=1\) and
\(\lambda y\le1\), the difference of logarithmic integrals
is the integral of \(e^z/z\) from \(\beta_E y\) to \(y\),
at most \(O(\lambda y e^y/y)\), and the factor
\(1-e^{-\lambda y}\) is comparable with \(\lambda y\).
For \(\lambda y>1\) this factor is bounded below and the
usual upper bound for the logarithmic integral suffices.
For the remaining signs use the same upper bound directly.
The exceptional zero in this statement, if present, is near
one and bounded away from zero. Over the rationals with trivial
upper field use the ordinary prime number theorem with classical
zero-free-region error.

Uniformly in this range
\[
 f_c(y)\ge \exp(y-O(B_E+\log(2T))).
\]
In fact there is a class of proportion at least \(1/d_E\),
and the bound on the exceptional zero used in the proof of
Theorem~\ref{vary13} gives \(1-e^{-\lambda U_0}\gg e^{-O(B_E)}\).
Since \(B_E=o(U_0)\) and \(H_*\ll\sqrt{U_0}\), deletions of at most
\(e^{U_0/2}\) ideals are harmless on a cell of width
\(\Delta=\exp(-aH_*/4)\), decreasing \(a\) if necessary.
Partition \((U_0,\infty)\) into intervals of this width,
closed at the right. Subtracting the two endpoint estimates,
using the derivative bound and \(\Delta f_c(y)\) as a lower
bound up to a constant for the integral on a cell starting at
\(y\), gives a relative error \(O(e^{-aH_*/2})\) for every cell
meeting \((U_0,T]\). Each contains at least \(e^{2U_0/3}\)
allowed ideals of its color eventually. Requiring a choice to
avoid at most \(N\) previously chosen ideals costs relative
\(O(Ne^{-2U_0/3})\). In a product cell one can therefore impose
all distinctness requirements and multiply the estimates, with
total relative error \(O(e^{-aH_*/3})\) since \(N\le T\)
eventually. This also excludes any discrete ideals already used.

\smallskip\noindent\emph{Freezing the prefix.}
In an ordered tuple the blocks with logarithmic sum at most
\(m_*U_0\) form a prefix. Freeze those blocks including every
prime in them. In the other blocks freeze the identities of
all slots at or below \(U_0\), specifying also which slots these
are. Discard impossible or repeated discrete choices. Every
remaining block has a free slot since otherwise its sum is at
most \(m_*U_0\). In one block use no prefix rule. The completely
discrete choices in either convention are counted exactly.
We now fix any such choice with \(k\ge1\) remaining blocks.

Let \(y\) be the vector of free log coordinates and \(L_i(y)\)
the sum in the \(i\)-th remaining block, including its fixed
part. The domain \(\mathcal P\) is given by \(y_j>U_0\),
strictly increasing \(L_i\), the total sum at most \(T\)
including the frozen prefix, and \(L_1>m_*U_0\) if the prefix
rule applies. For one block the last test is omitted.
There is a point \(z\) in this domain with slack at least
\(\sigma=\epsilon/(10T^2)\) in every inequality. Prescribe
\[
 L_i(z)=m_*U_0+\epsilon T\,i/(2k^2)
 \qquad (1\le i\le k).
\]
The frozen prefix costs at most \((t-k)m_*U_0\), and the extra
sum is at most \(\epsilon T/2\). In each block distribute the
excess above the fixed part plus \(U_0\) per free slot equally
among those slots. Each receives at least \(\epsilon T/(2k^2N)\)
extra. This proves the asserted slack, including the one-block case.

\smallskip\noindent\emph{Trapping the boundary cells.}
Let \(\mathcal P^+\) be the union of cells meeting \(\mathcal P\),
and \(\mathcal P^-\) the union of cells contained in it.
Each affine inequality loses at most \(N\Delta\) on a cell.
With \(\theta=4N\Delta/\sigma=o(1)\), the map
\(y\mapsto (1-\theta)y+\theta z\) sends \(\mathcal P^+\)
into \(\mathcal P\) and \(\mathcal P\) into \(\mathcal P^-\).
Indeed each slack after contraction exceeds \(N\Delta\) even
from an initial slack of \(-N\Delta\). The map is injective
and its Jacobian in \(u\le N\) free slots is \((1-\theta)^u\).
Each coordinate moves at most \((T+1)\theta\), so the logarithm
of the product density changes by at most \(3N(T+1)\theta\).
The integrated masses of the two unions thus differ from that
of \(\mathcal P\) by relative \(O_\epsilon(e^{-aH_*/8})\),
because every fixed power of \(T\) is \(\exp(o(H_*))\).
This argument does not ignore tuples on the strict order
boundaries. They are covered by the outer estimate and cannot
be required by the inner estimate.

The prime count lies between the counts on the two unions.
Use the product-cell estimate on both and sum the resulting
inequalities over the frozen choices. The constants were
independent of their number and of the order probability.
For the kernel assertion apply the one-block estimate to each
row assignment as in the proof of Theorem~\ref{vary13}. The
finite lift counts and the stabilizer divisions are unchanged,
and the weights before averaging are nonnegative. This proves
Theorem~\ref{cells14}.
\end{proof}

\subsection{Slack supplied by the remaining budget}\label{budgetproof15}
\begin{proof}[Proof of Theorem~\ref{budget15}]
All discrete and continuous coordinates cost at least \(\log 2\)
eventually. If \(N>T/\log 2\), both sides vanish. Thus we may
assume \(N\le T/\log 2\). The proof of Theorem~\ref{cells14}
up to and including the comparison on product cells uses the
bound on \(N\) only to absorb powers of \(N\) in the exponential
error. The new bound has the same effect. If \(U_0\ge T\)
everything is discrete and no comparison is needed.

Fix the prefix and all lower slots as in that proof. With several
blocks each remaining block sum must strictly exceed \(m_*U_0\).
Thus \(R_0\le0\) permits no completion. If \(0<R_0<1\) each such
sum is at most \(m_*U_0+R_0\). This proves the claimed list
bound, including all the prefix primes. With a single block
every free coordinate must strictly exceed \(U_0\) and is at
most \(U_0+R_0\). This proves both assertions in that convention
as well. Exact completion includes equality in the total budget
and excludes equality of consecutive block sums.

Suppose now \(R_0\ge1\). With several blocks, index the remaining
blocks from one through \(k\) and prescribe the sums
\[
 L_i(z)=m_*U_0+\frac{i}{2k^2}.
\]
Their total excess is \((k+1)/(4k)\le1/2\). In each block
the fixed sum plus \(U_0\) times the number of free slots
is at most \(m_*U_0\). Divide the difference from the prescribed
sum equally among its free slots. Each gains at least
\(1/(2k^2N)\) above \(U_0\). Adjacent sums have gap \(1/(2k^2)\),
also a lower bound on the gap from the prefix. For one block
set every free coordinate to \(U_0+1/(2u)\). In either case
the unused budget is at least \(1/2\). Hence for large \(T\)
all the relevant affine slacks are at least
\(\sigma=1/(10(T+1)^3)\), since \(k\le N\le T/\log 2\).

Use the cells of width \(\Delta=\exp(-aH_*/4)\)
from Theorem~\ref{cells14}. The contraction with
\(\theta=4N\Delta/\sigma\) costs at most
\(O(N(T+1)\theta)=O((T+1)^6\Delta)\) in the logarithm of the
integrated mass, including its Jacobian. This is
\(O(\exp(-aH_*/8))\). The two bounding unions thus give the
required comparison uniformly in the frozen identities.
The choices are disjoint because the prefix and the positions
at or below the cutoff are unique. Adding nonnegative estimates
and exact terms preserves the relative bound. This also proves
the zero assertion by the two bounding inequalities. The kernel
formula follows by the same nonnegative row sum and fixed
divisions as in Theorem~\ref{cells14}.
\end{proof}

\subsection{Logarithmic variation and conditional distributions}\label{weightproof16}
\begin{proof}[Proof of Theorem~\ref{weights16}]
Use the complete decomposition in Theorem~\ref{budget15}. Only terms with remainder at least one and some free slots require proof. They have \(u\le N\le T/\log 2\). On a product cell of width \(\Delta=\exp(-aH_*/4)\) the ratio of supremum to infimum is at most \(\exp(LN\Delta)\). Bound both the distinct-prime sum and its integral by multiplying their unweighted versions by these extrema. The unweighted estimate of Theorem~\ref{cells14}, including deletions and distinctness, therefore remains relative with additional error \(O(LN\Delta)\). This holds on both enclosing cell unions.

For the affine contractions of Theorem~\ref{budget15}, every coordinate moves by at most \((T+1)\theta\) with \(\theta=4N\Delta/\sigma\) and \(\sigma=1/(10(T+1)^3)\). The logarithm of the additional factor changes by at most \(LN(T+1)\theta\). The original comparison of densities and Jacobians now costs \(O((1+L)(T+1)^6\Delta)\) in the logarithm. Both additional errors are \(O(\exp(-aH_*/8))\) by the two little-oh assumptions. The same injections between inner, exact and outer domains yield the relative comparison, even for an empty inner mass. Nonnegative summation preserves both bounding inequalities. Increasing finite truncations cover the convergent case.

For any event on the discrete data set the other coefficients to zero. The same two bounds apply uniformly to every event and every intersection of events. Divide by the corresponding positive totals, using \(1/(1-t)=1+O(t)\) for \(0\le t\le1/2\), and take the supremum over events. Applying this inside any conditioning event proves the assertion, with no lower bound on its positive probability.
\end{proof}

\subsection{The comparison on convex domains}\label{convexproof18}
\begin{proof}[Proof of Theorem~\ref{convex18}]
Use a nonempty term with at least one free slot and the cells of
Theorem~\ref{cells14}. Put \(\Delta=\exp(-aH_*/4)\), with the
same constant \(a\) as in that proof, and
\(\theta=3\Delta/\sigma_*\). Take a center \(z\) of the given cube.
Eventually \(0<\theta<1/2\). Write \(A(y)=(1-\theta)y+\theta z\).
Let \(d\mu\) denote the product of the free logarithmic densities,
multiplied by the positive factor \(w\) of Theorem~\ref{weights16}.
On each product cell meeting \(D_*\) the weighted prime mass
without \(g\) or the domain restriction is its \(\mu\)-mass times
\(1+O(e^{-aH_*/8})\). This uses precisely the distinctness,
deletions and cell estimate in the preceding proof. It applies to
whole cells, including a cell meeting an endpoint.

Extend \(g\) by zero off \(D_*\), and on each such cell take its
supremum and infimum as step functions \(g^+,g^-\), respectively.
Use zero off the union of the cells. The actual prime sum lies
between the corresponding integrals of \(g^-\) and \(g^+\) against
\(\mu\), up to the two multiplicative cell errors. We compare these
integrals without requiring a bound on the oscillation of \(g\)
near a face.

If \(y\) is in a cell meeting \(D_*\), take any \(y'\) in that
intersection. We have
\[
 A(y)=(1-\theta)y'+\theta\big(z+(1-\theta)(y-y')/\theta\big).
\]
The point in parentheses belongs to the cube, so \(A(y)\in D_*\)
and \(g(A(y))\ge(1-\theta)^h g^+(y)\) on taking suprema.
Conversely for \(y\in D_*\), every \(y''\) in the cell containing
\(A(y)\) is the same convex combination of \(y\) and
\(z+(y''-A(y))/\theta\), again in the cube. Thus the whole cell
belongs to \(D_*\) and
\(g^-(A(y))\ge(1-\theta)^h g(y)\).
Both statements apply to the actual Borel set including its chosen
boundary points.

The map is injective with Jacobian \((1-\theta)^u\). The density
changes in logarithm by at most \((3+L)u(T+1)\theta\), by the
derivative bound and the hypothesis on \(w\). Put
\[
 \varepsilon_*=(2h+2u+(3+L)u(T+1))\theta.
\]
Changing variables in the two inequalities gives
\[
 e^{-\varepsilon_*}\int g^+\,d\mu
 \le \int_{D_*}g\,d\mu
 \le e^{\varepsilon_*}\int g^-\,d\mu .
\]
Since \(u\le T/\log 2\) and the logarithms in the hypotheses
are \(o(H_*)\), the error is exponentially small in \(H_*\).
The two inequalities handle a zero integral as well. Sum over the
frozen terms, keeping exact terms unchanged, and apply the same
inequalities to events and their intersections as in
Theorem~\ref{weights16}.
\end{proof}

\subsection{Fields supported on the ramification of a represented twist}
There is another way to sample the support, using a rational point
on a hyperelliptic twist. We specify the external input precisely.
Fix a separable integral binary form \(P\) of even degree \(n_P\ge6\).
Write \(T=Y^{1/n_P}\). Sample uniformly among distinct signed
squarefree integers \(d\) of absolute value at most \(Y\) for which
\[
         P(x,y)=d a^2,\qquad a\in\Z\setminus\{0\},\qquad
         \gcd(x,y)=1,\qquad \max(|x|,|y|)\le T Z_T .
\]
Use \(Z_T=(\log T)^{1/4}\) and suppose every irreducible factor
of \(P\) has degree at most six. Denote the least such height,
divided by \(T\), by \(W_T\). These choices lie in the applicable
range in either case of \cite[Theorem~K]{heights20}.
For largest factor degree at most five take the height exponent
\(a=11/10\), since \(Z_T\le T^{a-1}\) eventually. For largest
factor degree six take \(\rho=1/4<0.35215\).
Use no local tests. The product of primes of odd valuation is
\(|d|\), and the projective height is the maximum of the absolute
values of the primitive coordinates. The limiting coefficient
is positive by the unrestricted local choices. We use
\cite[Proposition~7.10]{heights20} for the joint law.
For disjoint fixed sets of good odd primes,
if their respective sums of the numbers of projective roots
divided by the prime diverge, the numbers of prime divisors of
\(d\) in those sets, centered by these sums up to \(T\) and
divided by their square roots, have independent standard normal
limits independent also of the limiting least height. No moving
tests are needed below.

Keep the finite exclusions \(\Sigma\) fixed and impose no
prescribed subfield. Put \(\mathcal P_+\) and \(\mathcal P_-\)
equal to the parts of
\(\mathcal P\) of residues \(1,3\bmod4\), discarding primes of
bad reduction of \(P\). Write \(S_\pm=S_\pm(d)\) for their subsets
dividing \(d\), and \(n_\pm=|S_\pm|\), \(S=S_+\cup S_-\),
\(n=n_++n_-\). Write \(b_\pm=b_\pm(T)\) for the two root sums
above and \(b=b_++b_-\). A field supported on \(S\) here means a
totally real multiquadratic field unramified outside \(S\), including
at two. For integers \(v,m\ge0\) let
\(\genfrac{[}{]}{0pt}{}{v}{m}_2\) denote the number of \(m\)-subspaces of
\(\F_2^v\), zero for \(m>v\). Write
\(r(J)=|J|-\mathbf 1_{J\cap S_-\ne\varnothing}\) for \(J\subseteq S\).

\begin{proposition}[Random support and prescribed genus]\label{randomsupport20}
Suppose \(b_-\to\infty\) and \(b_+\to\infty\).
With probability tending to one, the maximal field supported
on \(S\) has degree \(2^{n-1}\), is ramified at every prime in
\(S\), and has trivial genus group. For each fixed integer \(z\ge0\),
put \(m=n-1-z\). On \(n_-\ge2,\ m\ge1\) the number \(N_z(d)\)
of supported degree-\(2^m\) fields ramified at all of \(S\) is
\[
       \sum_{J\subseteq S}(-1)^{n-|J|}\genfrac{[}{]}{0pt}{}{r(J)}{m}_2
          =\genfrac{[}{]}{0pt}{}{n-1}{z}_2(1+O(n2^{-m})) .
\]
Every one has genus group \(\Cyc_2^z\) and both curves of
Lemma~\ref{twist19} have rank \(2^m\) over it.
For any such choice of field \(L_d\) the two identical statistics
\[
    \frac{\log_2\rk A_{37}(L_d)-b}{\sqrt b},\qquad
    \frac{\log_2\rk A_{243}(L_d)-b}{\sqrt b}
\]
have a common standard normal limit, independent of the limiting
\(W_T\). Define the statistics arbitrarily if the choice is
impossible. For \(P=x^6-2y^6\) one can take
\(b=(\log\log T)/36\).
\end{proposition}
\begin{proof}
By the quadratic discriminant formula the available characters
are exactly the products of the positive prime classes in \(S\)
using an even number from \(S_-\). Thus their space has dimension
\(r(S)\), and the same holds with \(S\) replaced by \(J\).
The multiquadratic correspondence identifies subfields of degree
\(2^m\) with \(m\)-subspaces. Every coordinate occurs on the
maximal space if \(n_-\ge2\), since we can pair any negative
residue with a second one. Inclusion--exclusion for missing
coordinates gives the sum. For each coordinate the subspaces
on which it is absent lie in a hyperplane of the \(n-1\)
dimensional space. The proportion in one such hyperplane is
\[
      \frac{2^{n-1-m}-1}{2^{n-1}-1}\le 2^{-m}
\]
by counting annihilating linear functionals. A union bound
gives the error term, using duality of subspaces. When every
prime occurs, the genus calculation of Lemma~\ref{power9}
has no ground class group contribution and the unit \(-1\)
maps to the indicator of \(S_-\). Indeed \(-1\) is a nonsquare
exactly at these primes, so this is a nonzero vector in the
inertia relation space. Consequently
the genus dimension is \(n-m-1=z\). This also gives the assertion
for the maximal field. The rank follows by decomposing the
rational point space into its character eigenspaces. Each is
the point space of the corresponding rational twist tensored
with \(\Q\), of dimension one by Lemma~\ref{twist19}.

The cited limit theorem gives \(n_-\to\infty\) and
\(n\to\infty\) in probability. Hence \(n2^{-m}\to0\) in
probability and a choice is possible with probability tending
to one. Applied to the single union it gives
\((n-b)/\sqrt b\) asymptotically standard normal jointly with
the independent limiting height. The difference in the normalized
rank is \(-(1+z)/\sqrt b\) on the event of existence.

For the sextic, primes of \(\mathcal P\) are \(1\bmod3\), so
one root gives six. Over \(E=\Q(\zeta_3)\), with \(\zeta_3\) a
primitive cube root of unity, adjoining the cube roots of \(2,6\)
gives degree nine by their independent valuations modulo three
at primes over two and three. Adjoining the square roots of
\(2,-23,-7,-1\) over \(E\) gives degree sixteen by the independence
of these classes modulo \(-3\) over \(\Q\). The two extensions
over \(E\) are disjoint and their compositum \(M\) is Galois of
degree \(288\) over \(\Q\). Its maximal abelian subfield is
generated by the five quadratic fields just listed, counting
\(E\), since conjugation inverts the two independent cubic actions.
The splitting field of \(X^3-4X+2\) has group \(S_3\) and unique
quadratic subfield \(\Q(\sqrt{37})\), not in \(M\). It is therefore
disjoint from \(M\).

For either residue modulo four, the conditions in \(M\) fix
\(E,\sqrt[3]2,\sqrt 2,\sqrt{-7},\sqrt{-23}\), prescribe one action
on \(\sqrt{-1}\), and allow either nontrivial action on \(\sqrt[3]6\).
The other cubic must have a three-cycle. Thus each density is
\((2/288)(2/6)=1/432\). The Mertens estimate for fixed Chebotarev
sets \cite{mert11}, applied to each conjugacy class and expanded
by taking logarithms, gives
\(b_\pm=(\log\log T)/72+O(1)\) after multiplication by six.
This proves the last claim.
\end{proof}

The prime set used for the sextic here has density \(1/216\)
before weighting by the six roots. Only the ramification of
the sampled square class enters the field construction. The
sampled quadratic field need not be contained in the maximal
supported field.

\begin{corollary}[Threshold for full support]\label{poisson20}
Keep the prime sets of Proposition~\ref{randomsupport20}, now
deterministic with \(n_-\to\infty\). Choose an \(m\)-subspace
uniformly in the available space, with \(0\le m\le n-1\).
If \(n2^{-m}\to\lambda<\infty\), the number of missing primes
converges to a Poisson variable of mean \(\lambda\). Thus the
proportion with full support tends to \(e^{-\lambda}\). If
\(n2^{-m}\to\infty\), that proportion tends to zero.
\end{corollary}
\begin{proof}
Write \(D=n-1\), and denote the number missed by \(H\).
For every fixed \(j\), once \(n_->j\), any \(j\) coordinate
functionals on the available space are independent. Indeed the
only nonzero relation is the row of weight \(n_-\). Annihilators
are uniform subspaces of dimension \(D-m\). Counting ordered
independent tuples in such a subspace and in the full dual space
gives, with \((x)_j=x(x-1)\cdots(x-j+1)\),
\[
   \mathbb E(H)_j=(n)_j
           \prod_{i=0}^{j-1}\frac{2^{D-m}-2^i}{2^D-2^i}.
\]
The expression is zero when \(D-m<j\). If \(\lambda=0\),
the first moment suffices. For \(0<\lambda<\infty\),
\(D-m\to\infty\) and the factorial moments tend to
\(\lambda^j\). The Poisson law is determined by these moments,
since it has a finite moment generating function everywhere.
This gives convergence in law and the probability at zero by
testing the interval \((-1/2,1/2)\). In the remaining case
\(D-m\to\infty\) as well, and the first two formulas give
\(\mathbb EH\sim n2^{-m}\to\infty\) and
\(\mathbb E(H)_2\sim(\mathbb EH)^2\). Chebyshev's inequality
finishes the proof.
\end{proof}

\begin{proposition}[A relative count in every dimension]\label{fourier20}
Let \(S\) be deterministic with \(h=n_-\ge2\) and put
\(z=n-1-m\) for an integer \(1\le m\le n-1\). Write \(N_z\)
for the count in Proposition~\ref{randomsupport20} on this
support. Uniformly in \(h,m\) as \(n\to\infty\),
\[
 \frac{N_z}{\genfrac{[}{]}{0pt}{}{n-1}{m}_2}
   =(1-2^{-m})^n
       \left(1+\frac{(-1)^h}{(2^m-1)^{h-1}}\right)
       \left(1+O(n2^{-n/2})\right).
\]
For \(m=1\) the count is exactly one if \(h\) is even and zero
otherwise. The relative estimate thus includes exponentially
small positive proportions for fixed \(m\ge2\).
\end{proposition}
\begin{proof}
An ordered basis of the chosen subspace gives the rows of
an \(m\times n\) matrix over \(\F_2\). Full support requires
every column to be nonzero. Membership of all rows in the
available space requires that the columns indexed by \(S_-\)
sum to zero. Let \(B_m\) count the matrices satisfying these
two conditions before imposing row independence. With
\(q=2^m\) the Fourier identity
\[
 {\bf1}_{v=0}=q^{-1}\sum_{t\in\F_2^m}(-1)^{t\cdot v}
\]
follows by pairing terms when a coordinate of \(v\) is nonzero.
The corresponding sum of \((-1)^{t\cdot x}\) over nonzero
columns \(x\) is \(q-1\) for \(t=0\) and \(-1\) otherwise.
Hence
\[
 B_m=\frac{(q-1)^{n-h}}q
         \big((q-1)^h+(q-1)(-1)^h\big)
     =\frac{(q-1)^n}q
         \left(1+\frac{(-1)^h}{(q-1)^{h-1}}\right).
\]
As a check on both the parity condition and the normalization, the same count admits a finite recursion with no asymptotic error. Keep \(n,h\) fixed. For \(j\ge1\) let \(F_j\) count the matrices included in \(B_j\) whose columns span \(\F_2^j\), and set \(F_0=0\) since \(n>0\). Sorting the matrices counted by \(B_m\) by their actual column span gives
\[
 F_m=B_m-\sum_{j=1}^{m-1}\genfrac{[}{]}{0pt}{}{m}{j}_2 F_j,
 \qquad
 N_z=\frac{F_m}{\prod_{i=0}^{m-1}(2^m-2^i)} .
\]
For each \(j\)-plane, any one isomorphism with \(\F_2^j\) preserves the nonzero conditions and the prescribed zero sum. Thus that plane supplies exactly \(F_j\) matrices. For full rank, two matrices have the same row space exactly when the ordered bases differ by a unique invertible matrix. Counting its columns successively gives the denominator. This derives an independent expression for the inclusion--exclusion sum in Proposition~\ref{randomsupport20}.

For \(m=1\) the only possible row consists of ones, proving
the exact statement. In that case the denominator in the
proposition is \(2^{n-1}-1\), giving the claimed estimate
also when \(h\) is even.

For \(2\le m<n/2\), a matrix of deficient rank has all its
columns in some hyperplane. There are \(q-1\) hyperplanes by
duality over \(\F_2\). Each admits exactly \(B_{m-1}\) such
matrices, using a fixed linear identification with
\(\F_2^{m-1}\). The last parenthesis in \(B_m\) is at least
\(2/3\), and that for \(B_{m-1}\) is at most two. Hence
\[
  \frac{(q-1)B_{m-1}}{B_m}
       \le 6(q-1)\left(\frac{q/2-1}{q-1}\right)^n
       \le 6\cdot 2^{m-n}.
\]
Each subspace contributes the same number of ordered bases.
The denominator for a proportion among ordered bases, without
the support condition, is
\[
 \prod_{j=0}^{m-1}(2^{n-1}-2^j)
   =2^{m(n-1)}\big(1+O(2^{m-n})\big),
\]
by choosing successive rows outside the previous span and
summing the excluded fractions. Division gives the formula.

For \(m\ge n/2\), the hyperplane estimate in the proof of
Proposition~\ref{randomsupport20} bounds the deviation of the
proportion from one by \(n2^{-m}\), independently of \(z\).
The first two factors of our formula together differ from
one by \(O(n2^{-m})\) since \(h\ge2\). They are bounded away
from zero for large \(n\). This gives the asserted relative
error throughout the remaining range.
\end{proof}

\begin{corollary}[Varying genus dimension]\label{movinggenus20}
In the sampling of Proposition~\ref{randomsupport20}, let
\(z=z_T(d)\) be any nonnegative integer prescription with
\(\Pr(n-1-z\ge2)\to1\). With probability tending to one there
is a full-support field of degree \(2^{n-1-z}\) and genus
group \(\Cyc_2^z\). For every such choice \(L_d\) and either
curve \(A\),
\[
 \left(W_T,\frac{\log_2\rk A(L_d)-(b-1-z)}{\sqrt b}\right)
          \ \Longrightarrow\ (W_\infty,G),
\]
where \(W_\infty\) is the limiting normalized least height
and \(G\) is an independent standard normal. Use any value
for the second statistic when the choice fails.
\end{corollary}
\begin{proof}
We have \(n\to\infty\) in probability, and both \(h=n_-\ge2\)
and \(m=n-1-z\ge2\) hold with probability tending to one.
Proposition~\ref{fourier20} gives a strictly positive count
uniformly on these events for large \(n\). The genus and rank
arguments of Proposition~\ref{randomsupport20} are pointwise
on the support. In particular the second coordinate equals
\((n-b)/\sqrt b\) exactly whenever the construction succeeds.
Apply \cite[Proposition~7.10]{heights20} to the union of the
two prime sets. The exceptional event has vanishing probability.
If \(z\) depends on \(d\), the centering is random. The law of
\(d\) remains uniform throughout.
\end{proof}

\subsection{Nested supports, genus dimensions and three curves}\label{nestedsec21}

Retain \(\mathcal P\) of Lemma~\ref{twist19}. Remove \(43\)
and the bad primes of \(P\) to obtain \(\mathcal P_2\).
Let \(\mathcal P_3\subset\mathcal P_2\) consist of primes
at which \(X^3+2X^2+2\) is also irreducible, and write
\(\mathcal P_\circ=\mathcal P_2\setminus\mathcal P_3\).
The subscripts 2 and 3 count the elliptic curves to be controlled.
The third curve is
\[
                  A_{43}:\ y^2+y=x^3+x^2 .
\]
Write \(S_i\) for the primes of \(\mathcal P_i\) dividing
\(d\), \(n_i=|S_i|\), and \(h_i\) for the number of those
primes congruent to \(3\bmod4\), for \(i=2,3,\circ\).
The following count also applies to deterministic nested
supports \(S_3\subset S_2\) in these prime sets, with
\(S_\circ=S_2\setminus S_3\).

For any finite set \(J\) of odd primes let \(V(J)\) be the
space of vectors in \(\F_2^J\) whose entries at primes
\(3\bmod4\) sum to zero. Let \(M(J)\) be the field generated
by square roots of the corresponding positive squarefree products.
As in Proposition~\ref{randomsupport20}, these are exactly
the quadratic characters available for totally real extensions
unramified at two and supported on \(J\).
For integers \(a,j\ge0\) put
\[
 \mathcal B(a,j)=\sum_{v=0}^{a}(-1)^{a-v}
             \binom av\genfrac{[}{]}{0pt}{}{v}{j}_2 .
\]
It counts \(j\)-subspaces of \(\F_2^a\) on which every coordinate
is nonzero as a functional, by inclusion--exclusion.

\begin{proposition}[Two prescribed genus dimensions]\label{nested21}
Suppose \(h_3\ge2\), \(n_\circ\ge1\). Choose nonnegative
integers \(z_2,z_3\) and set \(m_i=n_i-1-z_i\) for \(i=2,3\),
requiring \(m_3\ge1\). For \(m_2<1\) define the count to
be zero. Otherwise count fields \(L_2\subseteq M(S_2)\)
with \(L_3=L_2\cap M(S_3)\) such that each \(L_i\), \(i=2,3\),
has degree \(2^{m_i}\) over \(\Q\) and ramifies at every prime
of \(S_i\). Put \(j=m_2-m_3=n_\circ-(z_2-z_3)\).
The count vanishes unless \(1\le j\le n_\circ\).
In that range it is exactly
\[
 N_{z_3}(S_3)\,\mathcal B(n_\circ,j)\,2^{jz_3},
\]
where \(N_{z_3}(S_3)\) is the inclusion--exclusion count of
Proposition~\ref{randomsupport20} evaluated on \(S_3\).
The two genus groups are \(\Cyc_2^{z_i}\).
For \(A=A_{37},A_{243}\) the ranks over \(L_i\) are \(2^{m_i}\),
and \(\rk A_{43}(L_3)=2^{m_3}\). For each of these five
curve and field pairs the Tate--Shafarevich group is finite of
odd order.

For either of the first two curves let \(\Lambda_A\) be
\(A(L_2)\) modulo torsion. Write \(\Lambda_A^{\rm sum}\)
for the sum of its integral character eigensublattices for
\(\operatorname{Gal}(L_2/L_3)\). Then
\[
 \Lambda_A/\Lambda_A^{\rm sum}\simeq
     \bigoplus_{i=1}^j(\Z/2^i\Z)^{2^{m_3}\binom ji},
 \qquad
 \log_2[\Lambda_A:\Lambda_A^{\rm sum}]= j\,2^{m_2-1}.
\]
\end{proposition}
\begin{proof}
Projection to the coordinates of \(S_\circ\) gives a short
exact sequence
\[
 0\longrightarrow V(S_3)\longrightarrow V(S_2)
              \longrightarrow\F_2^{S_\circ}\longrightarrow0 .
\]
Surjectivity follows by correcting parity at a fixed prime
of \(S_3\) congruent to \(3\bmod4\). Let \(U_i\) correspond
to \(L_i\) under the multiquadratic correspondence. Intersecting
the fields means \(U_3=U_2\cap V(S_3)\), as is seen on
their quadratic subfields. Thus \(L_3\) is the largest subfield
of \(L_2\) unramified outside \(S_3\). First choose \(U_3\)
with full support. The image of \(U_2\) must have dimension
\(j\) and full support on \(S_\circ\). This gives the necessary
range and the second counting factor. For each such image
choose a linear lift to \(V(S_2)\). Modulo \(U_3\), the
possibilities for \(U_2/U_3\) are exactly the graphs, relative
to this lift, of maps from the image to \(V(S_3)/U_3\).
The latter space has dimension \(z_3\). All \(2^{jz_3}\)
maps work because support at the old primes is already ensured
by \(U_3\). They give distinct fields. In particular
\(\mathcal B(n_\circ,j)>0\) in the stated range, since the
all-ones vector can be extended to an independent list of
length \(j\). The unit relation at each level is nonzero by
\(h_2\ge h_3\ge2\). Lemma~\ref{power9} now gives the two genus
dimensions.

The rank calculation for the first two curves is the character
calculation of Proposition~\ref{randomsupport20}.
We detail the specialization of the additional arithmetic
input from \cite[Corollaries~9.12, 9.16 and 9.18]{strict21}.
For an odd prime \(q\) put \(q^*=(-1)^{(q-1)/2}q\).
Every allowed character is a product of \(q^*\)'s, since the
number of negative factors is even. Thus \(L_2\) lies in the
common signed tower there for conductors \(37,243\), while
\(L_3\) lies in the three-curve tower. The two auxiliary
discriminants are \(-7,-23\), with the required splitting
built into \(\mathcal P\). The curves there denoted \(E_*\)
and \(E_\diamond\) are \(A_{37}\) and \(A_{243}\).
All classes have even valuation at two, and both fields are real.
Thus the third rank on \(L_3\) is its full degree, the finiteness
assertions apply, and the field denoted \(F\) in the relative
index formula for either of the first two curves is \(L_2\).
The completed point lattice there is regular for
\(\operatorname{Gal}(L_2/\Q)\) over \(\Z_2\).

For clarity, the subgroup of order \(2^j\) therefore acts on
\(2^{m_3}\) copies of its regular lattice after completion,
one for each coset. Completion commutes with taking the kernels
which define the eigensublattices by flatness. In each copy
a sign eigenvector is an integral multiple of the column of
its character values, by translation from the identity. The
character matrix is a tensor product of \(j\) copies of the
two-by-two sign table, each of Smith form \((1,2)\). Tensoring
the changes of basis gives \(2^i\) with multiplicity
\(\binom ji\). No odd part is missed, since summing all the
unnormalized character projectors gives \(2^j\) times the
identity. Finally \(\sum_i i\binom ji=j2^{j-1}\), proving
the index formula.
\end{proof}

\subsection{A threshold for the difference of genus dimensions}\label{thresholdsec21}

For each \(i=2,3,\circ\) let \(b_i=b_i(T)\) be the sum of
\(s_P(q)/q\) over \(q\in\mathcal P_i\), \(q\le T\), where
\(s_P(q)\) is the number of projective roots modulo \(q\).
Thus \(b_2=b_3+b_\circ\). Suppose \(b_\circ\to\infty\) and
the two separate sums in \(\mathcal P_3\) for residues one and
three modulo four both diverge. Let \(\Phi\) denote the
standard normal distribution function.

\begin{corollary}[Transition and relative index]\label{threshold21}
Use the uniform sampling of Proposition~\ref{randomsupport20}.
Fix \(z_3\ge0\) and write \(z_2=z_3+k_T\) for a deterministic
integer \(k_T\ge0\). Let \(E_T\) be the event that the
hypotheses on \(h_3,n_\circ,m_3\) in Proposition~\ref{nested21}
hold and at least one such tower exists. If
\[
                   (k_T-b_\circ)/\sqrt{b_\circ}\longrightarrow x
                   \qquad(-\infty\le x\le\infty),
\]
then \(\Pr(E_T)\to1-\Phi(x)\).
For finite \(x\), choose any such tower on \(E_T\). For either
\(A=A_{37},A_{243}\), conditionally on \(E_T\), the vector
\[
 \left(W_T,\,
  \frac{\log_2\rk A_{43}(L_3)-(b_3-1-z_3)}{\sqrt{b_3}},\,
  \frac{\log_2[\Lambda_A:\Lambda_A^{\rm sum}]}
       {2^{m_2-1}\sqrt{b_\circ}}\right)
\]
converges to \((W_\infty,G_3,G_\circ-x)\) conditioned on
\(G_\circ>x\), where the two standard normals and the limiting
height are independent before conditioning.

For \(P=x^6-2y^6\),
\[
 b_3=\frac{\log\log T}{108}+O(1),\qquad
 b_\circ=\frac{\log\log T}{54}+O(1).
\]
For this form and fixed \(k_T=k\ge0\), the standardized
logarithmic ranks at the two levels have a bivariate normal
limit with correlation \(1/\sqrt3\), independent of
\(W_\infty\). Here for \(i=2,3\) the center is \(b_i-1-z_i\),
the divisor is \(\sqrt{b_i}\), and the curves are either
of the first two at the upper level and any of the three
at the lower level.
\end{corollary}
\begin{proof}
Apply \cite[Proposition~7.10]{heights20} separately to the
two residue subsets of \(\mathcal P_3\) to see that \(h_3\)
and \(n_3\) tend to infinity in probability. Applied jointly
to the disjoint sets \(\mathcal P_3,\mathcal P_\circ\) it gives
\[
 \left(W_T,\frac{n_3-b_3}{\sqrt{b_3}},
              \frac{n_\circ-b_\circ}{\sqrt{b_\circ}}\right)
                 \Longrightarrow (W_\infty,G_3,G_\circ).
\]
In particular \(n_\circ\to\infty\) in probability.
For fixed \(z_3\) the lower field exists with probability
tending to one by the hyperplane bound of
Proposition~\ref{randomsupport20}. The count in
Proposition~\ref{nested21} then makes the remaining condition
exactly \(n_\circ>k_T\), up to events of probability tending
to zero. Continuity at finite \(x\) and tightness at either
infinite endpoint prove the probability formula. At finite
\(x\) the limiting event has positive probability with null
boundary. The last coordinate is exactly
\((n_\circ-k_T)/\sqrt{b_\circ}\) and the middle one is
\((n_3-b_3)/\sqrt{b_3}\). Restriction of the joint limit
to that event and division by its probability prove the claim.
The choice among successful towers has no effect on these
statistics.

For the sextic, a single projective root at these primes gives
six, as in Proposition~\ref{randomsupport20}. Requiring the
third irreducible cubic divides each of the two densities
\(1/432\) computed there by three. Indeed its splitting field
has group \(S_3\) by Eisenstein at two and discriminant
\(-172\). Its quadratic field \(\Q(\sqrt{-43})\) is ramified
at \(43\), whereas all previous splitting fields are unramified
there. A nontrivial Galois intersection would contain this
quadratic field. Thus the density with the root condition
is \(1/1296\) per sign, or \(1/648\) in total, in agreement
with \cite[Corollary~9.18]{strict21}. Multiplying by six and
using \cite{mert11} gives \(b_3\), and subtracting from
\(b_2=(\log\log T)/36+O(1)\) gives \(b_\circ\).
When \(k_T\) is fixed the probability of success tends to one.
The standardized upper rank is
\[
 \sqrt{b_3/b_2}\,(n_3-b_3)/\sqrt{b_3}
       +\sqrt{b_\circ/b_2}\,(n_\circ-b_\circ)/\sqrt{b_\circ}.
\]
The first coefficient tends to \(1/\sqrt3\), proving the
correlation statement.
\end{proof}

\begin{corollary}[Unrestricted sampling and height weights]\label{free21}
Assume the truncated Vojta inequality on the powers of
the line used in \cite[Section~7.12]{heights20}.
More precisely, on the line with the reduced boundary of \(P\)
and on log resolutions \(X\) of its powers with reduced total
boundary \(D\) from the coordinate root divisors and consecutive
diagonals, assume
\[
 h_{K_X+D}(x)\le N^{(1)}(D,x)+\epsilon h_A(x)+O(1)
\]
for rational points outside a proper closed set, for each
\(\epsilon>0\) and ample \(A\). The finite count charges
each prime of contact once with weight \(\log q\), regardless
of the number of components met, away from fixed bad primes.

For any separable integral binary form of even degree
\(n_P\ge6\), omit the upper bound on \(\max(|x|,|y|)\) in
the sampling rule. Propositions~\ref{randomsupport20}
and~\ref{nested21} and Corollaries~\ref{movinggenus20}
and~\ref{threshold21} apply with the same respective prime-sum
hypotheses. One may also give each distinct represented class
probability proportional to \(W_T^\alpha\) for any fixed
\(0\le\alpha<n_P/2-2\). In the limiting assertions replace
the original height law \(\mu\) by
\[
           d\mu_\alpha(w)=
           \frac{w^\alpha\,d\mu(w)}{\int u^\alpha\,d\mu(u)} .
\]
The limiting prime statistics, transition probabilities and
independence from the limiting height are unchanged.
\end{corollary}
\begin{proof}
For primitive integral coordinates of a rational direction,
the signed squarefree representative of its nonzero value
is exactly \(d\) in the sampling rule. Conversely this
representative gives the required integral square factor.
The unrestricted orbit count and joint prime law now follow
from \cite[Proposition~7.22]{heights20}, with no finite tests,
including the direction at infinity. Thus the proofs above
apply to the unrestricted sample. Each support calculation
is deterministic once \(d\) has been drawn.

For the weight choose \(\alpha<\beta<n_P/2-2\).
By \cite[Corollary~7.24]{heights20} the uniform-sample
expectations of \(W_T^\beta\) are bounded for large \(T\).
For \(B>1\) this bounds the contribution of \(W_T>B\) to
the \(\alpha\)-moment by \(O(B^{\alpha-\beta})\).
Consequently the joint convergence against bounded continuous
functions persists after weighting: truncate the weight at
\(B^\alpha\), pass to the joint limit, then let \(B\) grow.
The normalizing moment has a finite positive limit because
the limiting height is positive almost surely. The limiting
product law therefore changes only in its height factor.
The same tail estimate shows that events of probability tending
to zero remain negligible. This includes failure of the
dimension hypothesis when it holds with probability tending
to one in the original sampling. For a dimension prescription
specified under the weighted sampling itself, use the weighted
joint limit directly in the proof of Corollary~\ref{movinggenus20}.
Finally the normal threshold has null boundary, so the same
conditioning argument applies.
\end{proof}

\smallskip\noindent\emph{Weights with the original height window.}
For the original sample with \(Z_T=(\log T)^{1/4}\) the
weighting conclusion also holds without truncated Vojta.
For largest factor degree at most five take
\(0\le\alpha<n_P/2-2\), and for largest factor degree six
take \(0\le\alpha<0.8172\). Indeed choose \(\beta>\alpha\)
in the same open upper range. By \cite[Theorem~K and
Proposition~7.7]{heights20}, or directly by the uniform
count there and the tail of its coefficient, the uniform
sample has
\[
 \Pr(W_T>t)\ll t^{2-n_P/2}(1+\log t)^{\ell-1}+E(T)
                   \qquad(1\le t\le Z_T),
\]
where \(\ell\) counts the irreducible factors and \(E(T)\)
is a negative power of \(T\) in the first case and
\((\log T)^{-0.2043}\) in the second. This follows by taking
the difference of counts at \(Z_T\) and \(t\), then dividing
by the total, of order \(T^2\). Integration against
\(\beta t^{\beta-1}\,dt\) gives a bounded \(\beta\)-moment
since \(Z_T^\beta E(T)\to0\). The preceding truncation proof
now applies in the original height window.

\subsection{Larger supports from the three fixed curves}

Let \(\mathcal P'_2\) be obtained from \(\mathcal P_2\)
by omitting the two auxiliary quadratic splitting tests
and keeping the finite exclusions. Impose on this set the
additional irreducible cubic for conductor \(43\) to obtain
\(\mathcal P'_3\), and set
\(\mathcal P'_\circ=\mathcal P'_2\setminus\mathcal P'_3\).
Thus the primes in \(\mathcal P'_i\) act by three-cycles
on nonzero two-torsion for each of these \(i\) curves.
When no form is specified omit the finite exclusions
belonging to \(P\).

\begin{proposition}[Two and three simultaneous ranks]\label{widegen24}
For \(i=2,3\) the two odd residues modulo four each contribute
density \(1/(2\cdot3^i)\) to \(\mathcal P'_i\).
Proposition~\ref{rankgain19} and Corollary~\ref{noseed19}
hold with this prime set for the indicated \(i\) curves
simultaneously and with \(36\) replaced by \(3^i\).
For fixed \(m,n\) within each possible genus group the
lower bound for the limiting inferior proportion with
both original ranks equal to \(2^m\) is \(9^{-n}\),
and for all three it is \(27^{-n}\).

With the primed sets the random and nested support results
of Propositions~\ref{randomsupport20} and \ref{nested21}
and Corollaries~\ref{movinggenus20} and \ref{threshold21}
hold with the prime sums recomputed, under the same divergence
conditions. For \(P=x^6-a y^6\) take \(a\in\Z\setminus\{0\}\)
such that its square class is independent of
\(-3,-1,37,-43\) over \(\Q\), and the classes of \(a,6\)
are independent modulo cubes over \(\Q(\zeta_3)\).
Then the new constants, including for \(a=2\), are
\[
 b_2=\tfrac19\log\log T+O(1),\qquad
 b_3=\tfrac1{27}\log\log T+O(1),\qquad
 b_\circ=\tfrac2{27}\log\log T+O(1).
\]
The limiting correlation is still \(1/\sqrt3\).
\end{proposition}
\begin{proof}
The two disjoint \(S_3\)-extensions of Lemma~\ref{twist19}
have compositum disjoint from the third. Its unique
quadratic subfield of discriminant \(-43\) is ramified
where the compositum is unramified. The quadratic characters
of the resulting direct product are generated by the
three signs, independent also of \(-1\). Chebotarev gives
the stated densities. Every positive squarefree product
congruent to one modulo four on the prescribed support
defines a real character with even valuation at two.
Proposition~9.36 of \cite{strict21} gives rank one
for each such character, odd finite Tate--Shafarevich
group and regularity of the completed point lattice on
every such real subfield. This is where variation of the
Heegner field is needed. In the counting proof each of
the two evaluation rows has density \(1/(2\cdot3^i)\)
instead of \(1/2\) before restriction. This multiplies
the main term by \(3^{-i\nu}\) for \(\nu\) new primes.
The support and index calculations use only these rank
and module statements once the primes are fixed. The
sampling theorem applies to the new disjoint sets exactly
as before, including independence of the least height.

To compute the sums let \(E=\Q(\zeta_3)\). The field
\[
             E(\sqrt[3]a,\sqrt[3]6,\sqrt a,\sqrt{-1})
\]
has degree \(2\cdot9\cdot4=72\) over \(\Q\), by the
independence assumptions and coprimality of the two
relative degrees. Its maximal abelian subfield is
\(E(\sqrt a,\sqrt{-1})\), since conjugation inverts
each cubic action. The two other cubic splitting fields
for conductors \(37,43\) are jointly disjoint from it:
a nontrivial Galois intersection would give a common
quadratic subfield by solvability and the abelianization
of \(S_3^2\). The square-class hypothesis excludes
all nontrivial products of the two signs.

Off the fixed exclusions, including the primes dividing
\(a\), irreducibility of \(X^3-6\) forces splitting in
\(E\). The root condition for the sextic then requires
fixing \(\sqrt a,\sqrt[3]a\) and gives six roots.
At fixed residue modulo four there are two choices
for the action on \(\sqrt[3]6\). The resulting density
per sign with a root is \(2/(72\cdot3)=1/108\)
for two curves and \(1/324\) for three. Multiplying
by six and summing both signs proves the constants by
\cite{mert11}. The ratio of the two prime sums tends
to \(1/3\), giving the stated correlation.
\end{proof}

For the unweighted unrestricted sample, the conclusion
of Corollary~\ref{free21} for either choice of supports
also follows under the single bounded-degree canonical
inequality of \cite[Corollary~7.23]{heights20}.
Indeed that result supplies the same count and joint
law used in the first paragraph of its proof, with
no upper height endpoint. For any fixed subcritical weight \(\alpha\), choose
\(\alpha<\beta<n_P/2-2\) and increase the cover dimension
as in \cite[Corollary~7.25]{heights20} for this \(\beta\).
Its bounded moment then supplies exactly the truncation
argument of Corollary~\ref{free21}. The cover dimension
in this last assertion can depend on the weight.

\section{Scope and open problems}
Theorem~\ref{uniform11} fixes \(K,p\) and the exclusions. It covers a number of new primes up to any fixed multiple of \(\log\log Y'\), with an explicit Euler correction. Theorem~\ref{moving12} permits larger orders and a moving subfield using an integral main term. It does not model wild ramification. The class group of \(L\) itself may be much larger than its
genus quotient. The rank calculations in
Proposition~\ref{rankgain19} and Corollary~\ref{noseed19}
count families selected by explicit prime conditions. The
following questions remain open here.
\begin{enumerate}
\item What is the joint law of the least height and the
logarithm of the rank if the twist \(d\) in
Proposition~\ref{randomsupport20} receives weight \(N_z(d)\)
for a fixed positive integer \(z\)? Here one samples pairs of
a twist and an admissible field uniformly, assigning zero
weight when the construction fails. Is there a local limit
theorem for the logarithm of the rank under either sampling law?
\item For the same two curves, what is the joint distribution of
the genus group and the two ranks at fixed \(m,n\) when the
restriction to \(\mathcal P\) is dropped? In particular can the
lower bound \(9^{-n}\) for simultaneous rank \(2^m\) be improved?
\item For a general elliptic curve and base field, what is the
least ramification count for a prescribed rank gain and genus
group? Can a positive proportion within a given stratum be
proved to gain rank outside a prescribed field?
\item If the prescribed field varies, when can the joint
correction in Corollary~\ref{joint19} still be evaluated using
a fixed list of Euler products and an explicit factor for the
excluded primes?
\end{enumerate}

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880895}{\texttt{10.5281/zenodo.25880895}}.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

Use Python 3.12 with assertions enabled. From the \texttt{checks}
directory run the CPU scripts below with the Python interpreter.
Each has reference output with the same stem and extension
\texttt{.txt}. The files for independent CPU reproduction need
no GPU software. The historical GPU comparisons describe the
separate generation of the prime lists.

The program \texttt{genus18.py} checks 20,808 rational inequalities for the contraction estimate. Compare the output with \texttt{genus18.txt}.

For the fixed-subfield example, the GPU implementation generated primes through \(2^{26}\) in four CUDA batches with the same hardware and software as the experiment below. On the host it counted pairs by a decreasing upper index. The independent \texttt{ideal\_pairs\_cpu.py} uses an ordinary sieve, Euler symbols and binary searches. It verifies the point and the doubling formula, enumerates both matrix strata and checks a smaller cutoff by direct summation. Both methods treat distinct primes above the same rational prime as distinct ideals.

The GPU implementation generated rational primes through \(2^{27}\) with PrimeLabCUDA 2.0.0 on a GeForce RTX 3050 Laptop GPU in eight consecutive batches, then used residue classes on the host. A split rational prime contributes two ideals. An inert one contributes a single ideal of square norm when that norm fits, and every rational unit is a square in the quadratic residue extension. The program \texttt{rows\_cpu.py} independently sieves the odd primes, checks Euler symbols, and reproduces the ordered digest and the four bins. Both digests encode each rational prime except two and five once in four little-endian bytes. The program \texttt{tame\_test.py} uses the bins, enumerates all row patterns and matrices, and compares the resulting counts with the closed expressions. This checks a finite calculation without constructing the individual fields.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The declaration \texttt{imageLayer} in \texttt{PowerLayers.lean} proves the intersection identity in Lemma~\ref{power9} once the short exact sequence has been constructed. The file \texttt{finite\_layers.py} compares the column-span recursion in Proposition~\ref{fourier20} with inclusion--exclusion and, for \(n\le7\), direct row reduction. The independent prime computation in \texttt{verify\_residues.py} gives \(439691\) and \(146571\) primes for the two and three simultaneous tests through \(2^{26}\), respectively. These are finite counts. The limiting densities use the disjointness argument in Proposition~\ref{widegen24}.

\section*{Provenance}

ChatGPT and Codex assisted with literature searches, mathematical arguments, drafting, code and checks.

\end{document}